\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=25mm,headheight=14pt]{geometry}
\usepackage{xcolor,booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\definecolor{ink}{gray}{0.08}
\definecolor{mist}{gray}{0.89}
\definecolor{faint}{gray}{0.97}
\usepackage[colorlinks,allcolors=ink,bookmarksnumbered]{hyperref}
\tikzset{
  chart/.style={font=\small,>=Stealth,line width=.55pt},
  block/.style={draw=ink,fill=mist,minimum height=7.3mm,align=center,inner sep=3pt},
  probe/.style={draw=black!75,dashed,fill=white,minimum height=7.3mm,align=center,inner sep=3pt},
  plate/.style={draw=black!75,fill=faint,minimum height=7.3mm,align=center,inner sep=3pt},
  flowarrow/.style={->,draw=ink,line width=.75pt},
  mute/.style={font=\small\sffamily,text=black!85}
}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}

\newcommand{\ii}{\mathrm i}

\newcommand{\ind}{\mathbf 1}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\smallhead}[1]{\smallskip\noindent\textbf{#1.}\enspace}

\DeclareMathOperator{\Real}{Re}

\allowdisplaybreaks[1]
\newcommand{\PaperTitle}{Symmetry and Uniqueness in Coefficient-Constrained Approximation of Binary Harmonic Tensors}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={YURI ODAGIRI},pdfsubject={Preprint}}
\title{\bfseries\fontsize{16}{20}\selectfont
  Symmetry and Uniqueness in Coefficient-Constrained\\Approximation of Binary Harmonic Tensors}
\author{\href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}
\date{Preprint \enspace$\cdot$\enspace 28 December 2026}

\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
For a nonzero real binary harmonic tensor
$T_d(c)=\Real(c(e_0+\ii e_1)^{\otimes d})$ we minimize squared
Frobenius error over sums of $k$ real products with unit factors
and coefficients bounded in magnitude by $A|c|$. When $2\le k<d$,
every term reaches the cap for $0\le A\le1$. For $k=2<d$ both terms
reach it for all $A$, and a single angle determines an optimal
difference of symmetric powers.

For $k=2<d$ at every positive cap and for $3\le k<d$ at all
sufficiently large caps, all minimizing decompositions arise from
one signed power sum by slot rotations of product one, compensating
sign changes and term permutations. The minimizing tensors form
a torus with exactly $d$ symmetric points. Every tensor on the
torus has a unique feasible $k$-term decomposition up to compensating
sign changes and term permutations. Fix any such tensor. For
$d\ge2k-1$ its $k$-term decomposition remains unique without the cap.
For $d\le2k-2$ every strict relaxation allows a $(2k-d-1)$-dimensional
local family of decompositions of the same tensor.

At large caps exactly $k-2$ coefficients saturate for $3\le k<d$.
For fixed $2\le k<d$ the minimum is analytic in $A^{-2/(k-1)}$
near zero. We compute the first two corrections to the uncapped
infimum using an extremal problem for real roots.
\end{abstract}

\section{Symmetry under a coefficient bound}\label{sec:intro}

Can one choose an optimal approximation to a symmetric tensor
with all terms symmetric? We study this question on the plane,
with a separate upper bound for each term. Our targets are
\[
 T_d(c)=\Real(c(e_0+\ii e_1)^{\otimes d}),\qquad c\in\CC,\quad d\ge1,
\]
in the standard basis $e_0,e_1$ of $\RR^2$. These are precisely
the real symmetric trace-free tensors on the plane
\cite[Lemma~1.1]{approximation}. Identify $x\in\RR^2$ with
$z(x)=x_0+\ii x_1$ and write $x^\perp=(-x_1,x_0)$. The target
paired with a product of unit vectors $u_i$ gives
$\Real(c\prod_i z(u_i))$. Its squared Frobenius norm is
$2^{d-1}|c|^2$.

With no coefficient bound, the infimum of the squared Frobenius
error over sums of $k$ products is $|c|^2 B_{d,k}$, where
$B_{d,k}=\sum_{j=k}^{d-1}\binom{d-1}{j}$. For $2\le k<d$ and
$c\ne0$ this infimum is unattained, and every coefficient with unit
factors diverges in magnitude along a minimizing sequence
\cite[Theorems~1.2 and~5.1]{approximation}.

\smallhead{The size of the coefficients}
Fix $c\ne0$ and $2\le k<d$. Write
\begin{equation}\label{eq:gap}
 Y=\sum_{j=0}^{k-1}\lambda_j\bigotimes_{i=1}^d v_{ij},
 \qquad v_{ij}\in S^1\subset\RR^2,\quad \lambda_j\in\RR,\qquad
 \delta(Y)=\frac{\norm{T_d(c)-Y}_F^2}{|c|^2}-B_{d,k}.
\end{equation}
Zero coefficients are allowed. For $A\ge0$ let $G(A)$ denote the minimum of
$\delta(Y)$ subject to $|\lambda_j|\le A|c|$ for every $j$.
Let $G^{\rm sym}(A)$ be the corresponding minimum with a common
unit factor within each term, so each product is a symmetric power.
Both minima exist by compactness and are positive by nonattainment.
The excess in squared relative error is $2^{1-d}\delta(Y)$.

Two terms always allow a symmetric solution for $d\ge2$. With three terms
no optimum is symmetric for $d\ge18$ and $0<A\le13/10$ \cite{breaking}.

For each $2\le k<d$, symmetric solutions exist at all sufficiently large
caps. We then determine all solutions, including those whose factors
differ across slots.

\smallhead{Exact minimizers under a finite bound}
Let $\mathcal T$ be the group of slot rotations
$q=(q_1,\ldots,q_d)\in(S^1)^d$ with $\prod_i q_i=1$. Here we
identify $\RR^2$ with $\CC$ and rotate by complex multiplication.
These rotations fix $T_d(c)$. Changing a factor's sign also requires
changing the sign of its coefficient.

\subsection{Saturation and the two-term solution}
\begin{theorem}[Saturation and two-term orbits]\label{thm:small}
Let $c\ne0$ and $A\ge0$. Extend the definitions of $G,G^{\rm sym}$ and
\eqref{eq:gap} to $1\le k\le d$.
Every decomposition attaining $G(A)$ under the cap satisfies
\begin{equation}\label{eq:floor}
 \min\{A,1\}|c|\le|\lambda_j|\le A|c|\qquad(0\le j<k).
\end{equation}
In particular, all coefficients reach the cap for $A\le1$.
At $A=0$ the only minimizing tensor is zero. All coefficients
vanish, the unit factors are arbitrary and
$G(0)=G^{\rm sym}(0)=2^{d-1}-B_{d,k}$.

For $k=2$ and $d\ge3$, both coefficients reach the cap for all
$A$, and
\begin{equation}\label{eq:pair}
 G(A)=G^{\rm sym}(A)=
 d+\min_{0\le\theta\le\pi/d}
 \left\{2A^2(1-\cos^d\theta)-4A\sin(d\theta/2)\right\}.
\end{equation}
For the rest of the case $k=2$, $d\ge3$, assume $A>0$.
The minimizing angle $\theta$ lies in $(0,\pi/d)$ and is the
unique solution in $[0,\pi/d]$ of
\begin{equation}\label{eq:angle}
 A\sin\theta=\frac{\cos(d\theta/2)}{\cos^{d-1}\theta}.
\end{equation}
Put $r=e^{\ii\theta}$ and choose any $u\in S^1$ with
\begin{equation}\label{eq:pairphase}
 c(1-r^d)u^d=|c(1-r^d)|.
\end{equation}
Then $A|c|\big(u^{\otimes d}-(ru)^{\otimes d}\big)$ is optimal.
All minimizing decompositions arise from it by $\mathcal T$,
factor signs with compensating coefficient signs, and term
permutations. The minimizing tensors form a $(d-1)$-torus with
exactly $d$ symmetric points. Each minimizing tensor has a unique two-term
decomposition with unit factors up to signs and permutation,
even without imposing the cap on the decomposition.

For $k=d=2$ the two minima coincide and equal
$2(1-\min\{A,1\})^2$ for all $A\ge0$.
\end{theorem}

\subsection{The large-cap classification}

For $k\ge3$ the two terms that eventually fall short of the cap
correspond to the endpoints of an optimal interpolation grid.

For real nodes $y_j$ put $D_j(y)=\prod_{\ell\ne j}(y_j-y_\ell)$
and define
\begin{equation}\label{eq:nodes}
 V_k=\min\left\{\sum_j y_j^2\,\middle|\,
 y_0>\cdots>y_{k-1},\quad \sum_j y_j=0,\quad
 |D_j(y)|\ge1\ \text{for all }j\right\}.
\end{equation}
The barycentric weights $1/D_j$ are the leading
coefficients of the Lagrange basis polynomials.

The unique minimizing tuple $y^*$ and the value $V_k>0$
are determined in \cite{nodes}. We use the nodal products and
the multipliers for the tight constraints.

\newpage
\begin{theorem}[Classification for sufficiently large caps]\label{thm:cap}
Let $2\le k<d$, $n=k-1$ and $t=A^{-1/n}$. There is a finite
$A_0(d,k)$ such that for every $A>A_0(d,k)$ and every $c\ne0$ the
following hold.
\begin{enumerate}
\item The two minima coincide. There are real analytic functions
$F,R$ near zero, depending only on $d,k$, such that
\[
 G(A)=G^{\rm sym}(A)=F(t^2),\qquad
 F(s)=\binom d{k+1}V_k s+B s^2+s^3R(s).
\]
Formula~\eqref{eq:quartic} gives the fourth-order coefficient $B$. The remainder in $t$ is
$O_{d,k}(t^6)$ uniformly in $c$.
\item All minimizing decompositions arise from one signed power
sum by the action of $\mathcal T$, factor sign changes and term
permutations. Ordering the terms by the decreasing nodes of
Theorem~\ref{thm:branch}, we find that exactly the $k-2$ interior coefficients
reach the cap for $k\ge3$. For $k=2$ both reach it.
\item The minimizing tensors form one orbit homeomorphic to
$(S^1)^{d-1}$, with exactly $d$ symmetric points. Each minimizing tensor has a unique
decomposition of the form~\eqref{eq:gap} obeying the bound, up to
signs and permutations.
\item For $d\ge2k-1$ uniqueness holds among all decompositions
of the form~\eqref{eq:gap}. For $d\le2k-2$ and every $\Lambda>A|c|$,
each fixed minimizing tensor admits infinitely many inequivalent
such decompositions with $|\lambda_j|<\Lambda$ for all $j$.
Locally the unrestricted decompositions in this last case
have $2k-d-1$ free parameters (Theorem~\ref{thm:dimension}).
\end{enumerate}
\end{theorem}

For example, $d=3$, $k=2$ gives
$G(A)=1/(2A^2)+1/(4A^4)+O(A^{-6})$.
For $k\ge3$ the proof gives no effective starting cap for this
classification. For $k=2$ the orbit description holds at every positive cap by Theorem~\ref{thm:small}.

For $k=3$ at large caps, relaxing the bound on representations
of a given minimizer leaves one free parameter in order four
and none in order five. The original cap selects one decomposition
up to signs and order in either case.

\subsection{The cost of the cap and the limiting weights}

The next estimate follows from Theorem~\ref{thm:cap}(1), but we
prove it first, without assuming the two minima coincide. We use
its leading term to find the limiting fractions in
Theorem~\ref{thm:profile} and to prove exact alignment in
Section~\ref{sec:alignment}.

\begin{theorem}[Two-sided bounds for the excess]\label{thm:coefficients}
Fix $c\ne0$ and $2\le k<d$. Problem~\eqref{eq:nodes} has a unique
minimizer $y^*$ and $V_k>0$. Put $C=\binom d{k+1}V_k$ and
$t=A^{-1/(k-1)}$. For some $D_0>0$ and all sufficiently large $A$,
\[
 Ct^2-D_0 t^4\le G(A)\le G^{\rm sym}(A)\le Ct^2+D_0 t^4 .
\]
Thus for $H=G$ or $G^{\rm sym}$,
\[
 \left|A^{2/(k-1)}H(A)-C\right|\le D_0 A^{-2/(k-1)},\qquad
 \lim_{A\to\infty}A^{2/(k-1)}H(A)=C .
\]
\end{theorem}

Halving a small allowed excess multiplies the
least necessary cap by a factor tending to $2^{(k-1)/2}$
(Corollary~\ref{cor:budget}).

\smallhead{The fraction of the cap used by each term}
Call a sequence of sums~\eqref{eq:gap} asymptotically optimal if
$A\to\infty$, $|\lambda_j|\le A|c|$ for all $j$ and
$\delta(Y)/G(A)\to1$. Index the coefficients by the nodes of
\eqref{eq:nodes}, from largest node to smallest. The endpoint
indices are $0$ and $n=k-1$.

\begin{theorem}[Limiting fractions of the cap]\label{thm:profile}
Fix $c\ne0$ and $2\le k<d$. For every asymptotically optimal sequence
one can relabel the terms at each step so that
\[
 \lim_{A\to\infty}\frac{|\lambda_j|}{A|c|}
 =\frac1{|D_j(y^*)|}
 =\begin{cases}
 1 & 0<j<n\ \text{or}\ k=2,\\
 1/2 & j=0,n\ \text{and}\ k\ \text{odd},\\
 a_n & j=0,n\ \text{and}\ k\ge4\ \text{even}.
 \end{cases}
\]
For even $k\ge4$ ($n$ odd), $a_n$ is the unique solution in $(0,1/2)$
of the integral equation of \cite[Theorem~4.1]{nodes}. As $k$ tends to
infinity through even integers, $n^3(1/2-a_n)\to8/\pi^2$.
\end{theorem}

For $k\ge3$ the interior ratios tend to one on any asymptotically
optimal sequence. For exact minimizers Theorem~\ref{thm:cap} gives
equality at every sufficiently large finite cap.

For odd $k\ge3$ scale the Chebyshev extrema $\cos(j\pi/n)$.
For $k=2m+2\ge4$ let $f_a$ be the monic Jacobi polynomial
of degree $m$ with parameters $(-a,a)$. The integral equation
is $\int_{-1}^1(x^2-1)f_a(x)f_a(-x)\,dx=0$.
Scale the roots of the integrand at $a=a_n$ to obtain $y^*$.
One can also compute $V_k$ directly \cite[Section~6]{nodes}.
The large-$k$ assertion is separate from the fixed-$k$ limit in $A$.

\subsection{Relation to earlier results}\label{sec:related}

\smallhead{Symmetry}
A best rank-one approximation to a real symmetric tensor can
always be chosen symmetric \cite[Theorem~9]{friedone}.
For higher rank, Friedland and Stawiska \cite[Theorem~8.2]{fs}
obtain a unique symmetric best approximation under a border
rank constraint on an open semialgebraic set, for a range of
ranks. On our family the corresponding nearest tensors in
the real closure form a torus for $1\le k<d$
\cite[Theorem~3.1]{approximation}. Here the feasible set depends
on the individual weights. For another constraint, Mickelin and
Karaman \cite[Theorem~4.13]{mk} exhibit a symmetric tensor for
which no optimal orthogonal rank-two approximation is symmetric.

\smallhead{Uniqueness of the terms}
The boundary $d=2k-1$ has classical sources. For $k\ge2$ and
distinct factor lines in every slot, the Kruskal condition for
$k$ nonzero terms reduces to $2k\le d+1$
\cite[Theorem~1]{lp}. For a sum of binary powers, see
Sylvester's criterion and its field dependence in
\cite[Theorem~2.1 and Corollary~2.2]{reznick}.
In affine coordinates the power sums lead to the real Prony
problem. Goldman, Salman and Yomdin \cite[Theorem~2.3]{gsy}
describe the solution sets for prescribed moments, including
the freedom left by moments through degree $2k-2$ on $k$ nodes.
Local invertibility of the full Prony map at distinct nodes
with nonzero amplitudes is classical \cite[Theorem~4.4]{by}.
We give direct arguments in Section~\ref{sec:orbit}. The point
here is to recover the local dimension for arbitrary products
and show how the original cap selects one decomposition in
that family.

\smallhead{Coefficient growth}
For divergence of the largest coefficient under rank jumps
or nonattainment see \cite[Proposition~4.8]{dsl}
and \cite[Example~1 and Theorem~1]{zhou}. For three-way
tensors Stegeman and De Lathauwer \cite[Theorem~2.2]{stegeman}
study alignment in each slot when all coefficients diverge
and the limit has higher rank. For two or three terms see
\cite[Theorem~4.1]{hack2} and \cite[Theorem~1.2]{hack3} on
the growth required to approximate a fixed higher-rank limit.
Here the original target is at positive distance from the
rank constraint. We study the excess in squared error while
allowing the nearest tensor in the closure to vary.

\subsection{Proof strategy}\label{sec:guide}

A spare slot gives the coefficient floor \eqref{eq:floor}.
For two terms a common angle reduces the problem to three
scalar variables (Section~\ref{sec:pair}). For $d\ge3$ the
stationarity equations then force both weights to the cap.
Equality in the angle comparison determines all optimal pairs.
A test with one conjugated factor detects the rotations fixing a
given minimizer (Section~\ref{sec:pairclass}).

For general $k$ we let $A$ grow. A Vandermonde system gives a
symmetric construction. Mixed moments recover its nodes from
arbitrary near-optimal products
(Sections~\ref{sec:nodes}--\ref{sec:profile}).

The central difficulty at a large finite cap is that replacing the factors
by their averages could violate a coefficient bound. In
Section~\ref{sec:alignment} we preserve the low moments and dilate
the nodes just enough to restore feasibility. The gain in squared
error forces exact alignment. The certificates then give positive
multipliers for an analytic family of strict minima
(Section~\ref{sec:branch}). Section~\ref{sec:orbit} classifies
the orbit. There we use perpendicular contractions to prove
uniqueness and interpolation on two lists of nodes to exhibit
its failure when the bound is relaxed. A local moment map counts all
free parameters. We use stationarity to
compute the next term of the minimum in Section~\ref{sec:quartic}. Finally
Section~\ref{sec:budget} inverts the leading error law.

\section{Which coefficients reach the cap?}\label{sec:weights}

We begin with Theorem~\ref{thm:small}. Throughout this section
$c\ne0$ and $A\ge0$. We first use a spare slot,
then study the geometry of two products.

\subsection{A lower bound at every minimum}

Take a minimizing decomposition with $1\le k\le d$. Fix a term
and write $E$ for the target minus the other $k-1$ terms.
There is a unit product $P$ with $\langle E,P\rangle=|c|$.
Indeed, in $k-1$ distinct slots choose factors perpendicular to
those of the other terms, one term per slot. All those products
are now orthogonal to $P$. Choose the remaining unit factors
so that $c\prod_i z(P_i)=|c|$, which is possible since at least
one slot is free.

Put $m=\min\{A,1\}|c|$. The choice $mP$ changes $\norm E_F^2$
by $m^2-2m|c|\le-m^2$. Write the actual term as $wU$ and set
$r=\langle E,U\rangle$. If $|w|<m$, comparison with both $mU$ and
$-mU$ gives
\[
 w^2-2wr\le m^2\mp2mr,\qquad w-m\le 2r\le w+m .
\]
Thus $w^2-2wr\ge-m|w|>-m^2$, a contradiction.
This proves \eqref{eq:floor}. At $A=0$ the bound forces
$\lambda_j=0$ independently of the factors. Substituting $Y=0$
in \eqref{eq:gap} gives both stated values.

\subsection{Reducing two products to a single angle}\label{sec:pair}

Eisenmann and Uschmajew \cite[Proposition~3.1]{eu} symmetrize
a real rank-two tensor while preserving its Frobenius norm and
without increasing its spectral norm. Here we fix the magnitudes
of both coefficients and minimize the error against a given target.

Take $k=2$, $d\ge2$. Put $\rho=|c|$ and let $a,b\in[0,A\rho]$ be
the magnitudes of the two coefficients. Absorb signs into one
slot and write $Y=aP-bQ$ with unit products $P,Q$. Let $z_i$
be the relative phase $z(Q_i)\overline{z(P_i)}$ and put
$Z=\prod_i z_i$, $R=\prod_i\Real z_i$. Then
\[
 \norm Y_F^2=a^2+b^2-2abR,\qquad
 \langle T_d(c),Y\rangle=\Real\Big(c\Big(a\prod_i z(P_i)
                                       -b\prod_i z(Q_i)\Big)\Big).
\]
The complex difference inside the parentheses has length
$D=(a^2+b^2-2ab\Real Z)^{1/2}$. In particular the correlation
is at most $\rho D$.

Choose $\theta=|\arg Z|/d$ with principal argument in $(-\pi,\pi]$.
Figure~\ref{fig:pair} illustrates the key comparison
\[
 \Real Z=\cos(d\theta),\qquad R\le\cos^d\theta.
\]
If $R\le0$ the inequality follows from $\theta\le\pi/2$.
Otherwise negate the even number of $z_i$ with negative real parts. This leaves
both products $Z,R$ unchanged. Write the new phases as
$e^{\ii x_i}$ with $|x_i|\le\pi/2$. By the arithmetic--geometric
mean inequality and concavity of cosine on this interval,
\[
 R^{1/d}\le\frac1d\sum_i\cos x_i
 \le\cos\Big(\frac1d\sum_i x_i\Big)\le\cos\theta.
\]
The last step uses $|\sum_i x_i|\ge|\arg Z|$.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[chart]
 \node[mute] at (1.95,1.25) {relative phases};
 \node[mute] at (8.35,1.25) {one common angle};
 \foreach \x/\a/\lab in {0/63/{x_1},1.95/12/{x_2},3.9/39/{x_3},
                          6.4/38/{\theta},8.35/38/{\theta},10.3/38/{\theta}}{
   \draw[black!55] (\x-.05,0) -- (\x+.98,0);
   \draw[dashed,black!60] (\x+.88,0) arc[start angle=0,end angle=90,radius=.88];
   \draw[flowarrow] (\x,0) -- ++(\a:.88);
   \draw[black!70] (\x+.32,0) arc[start angle=0,end angle=\a,radius=.32];
   \node at (\x+.42,-.39) {$\lab$};
 }
 \draw[flowarrow] (5.05,.3)--(6.15,.3);
 \node[plate,minimum width=44mm] (leftp) at (2.32,-1.13) {$R=\prod_i\cos x_i$};
 \node[block,minimum width=44mm] (rightp) at (8.75,-1.13) {$\cos^d\theta$};
 \draw[flowarrow] (leftp)--node[above] {$\le$} (rightp);
 \node at (5.55,-2.02) {$\cos(\sum_i x_i)=\cos(d\theta)$ \quad same length $D$};
\end{tikzpicture}
\caption{Why two powers suffice. The sketch illustrates three slots
with $R>0$ after sign changes. Arrows in the dashed arcs show relative
phases measured from the horizontal. Replacing the angles by
$\theta=|\arg Z|/d$ preserves $\Real Z$ and can only increase the
product of real parts. Thus the squared norm of the sum can only
decrease at fixed $D$.}
\label{fig:pair}
\end{figure}

Conversely take two powers whose unit directions are separated by
$\theta$. Then $R=\cos^d\theta$. A common rotation multiplies the
complex difference by a $d$th power of a unit phase. Choose it to
attain correlation $\rho D$, using any rotation if $D=0$. Thus at fixed
$a,b$ the minimum squared error minus $\norm{T_d(c)}_F^2$ is the
minimum over $0\le\theta\le\pi/d$ of
\begin{equation}\label{eq:paircost}
 f(a,b,\theta)=a^2+b^2-2ab\cos^d\theta-2\rho D,\quad
 D=\sqrt{a^2+b^2-2ab\cos(d\theta)}.
\end{equation}
The power construction works for every real $\theta$. Hence
$G=G^{\rm sym}$ and a minimizing triple also minimizes $f$ with
the angle unrestricted.

\subsection{Why neither weight can fall short for two terms}

Let $d\ge3$ and take the triple associated with any minimizing
decomposition, ordered so that $a\le b$. For $A\le1$ we already
have saturation. For $A>1$ we know $\rho\le a\le b\le A\rho$.
At $\theta=0$ the value of $f$ is at least $-\rho^2$, whereas
$f(\rho,\rho,\pi/d)\le-2\rho^2$. Thus $\theta>0$ and $D>0$.
Write $q=\cos\theta$, $s=\sin\theta$, $\phi=d\theta/2$.

Suppose $a<A\rho$. Since $f$ is minimized even with the angle
unrestricted, both $\theta$ and $a$ can vary freely near the
minimum. Differentiating \eqref{eq:paircost} gives
\[
 D q^{d-1}s=\rho\sin(2\phi),\qquad
 D(a-bq^d)=\rho(a-b\cos(2\phi)).
\]
These equalities contradict the strict inequality
\begin{equation}\label{eq:slope}
 \sin(2\phi)(a-bq^d)<(a-b\cos(2\phi))q^{d-1}s.
\end{equation}

To prove it, first observe that, for integers $j\ge1$ and
$0\le x\le jx\le\pi/2$,
\[
 j\sin x\cos(jx)\le\cos x\sin(jx).
\]
Indeed, in passing from $j$ to $j+1$ the right side minus the
left side becomes the previous difference times $\cos x$ plus
$(j+1)\sin^2 x\sin(jx)$. Take $x=\theta/2$ and $j=d-2$.
Multiplying by $2\sin x$ gives
\[
 (d-2)(1-q)\cos(\phi-\theta)\le s\sin(\phi-\theta).
\]
Since $0<q<1$ and $d-1>1$, the strict Bernoulli inequality yields
\[
 \cos\phi \le [1+(d-1)(q-1)]\cos(\phi-\theta)
 < q^{d-1}\cos(\phi-\theta).
\]
Expand the last cosine and multiply by $2\sin\phi>0$ to obtain
\[
 \sin(2\phi)(1-q^d)<(1-\cos(2\phi))q^{d-1}s .
\]
Multiplying by $a$ gives \eqref{eq:slope} for $b=a$. Increasing
$b$ adds $(b-a)q^{d-1}\sin((d-1)\theta)\ge0$ to the difference
of the two sides, proving the claim. We conclude $a=b=A\rho$.

\subsection{Determining the angle}

For $0\le\theta\le\pi/d$ and equal weights $a=b$, $D=2a\sin(d\theta/2)$.
Since $2^{d-1}-B_{d,2}=d$, saturation gives \eqref{eq:pair}.
For $A>0$, the expression to be minimized in \eqref{eq:pair}
still bounds $G(A)-d$ above for all real angles. Indeed the
construction then gives the same expression with $|\sin\phi|$ in
place of $\sin\phi$. Differentiation at a minimizing angle therefore
gives \eqref{eq:angle}, excluding both endpoints.

To check uniqueness, the left side of \eqref{eq:angle} is strictly
increasing and the right side is nonincreasing. For the latter,
use the preceding sine inequality again with $x=\theta/2$ and
$j=d-2$. Multiplication by $2\cos x$, together with
$\cos\phi\le\cos(\phi-\theta)$ and $\cos^2 x\le1$, gives
\[
 (d-2)\sin\theta\cos\phi\le2\sin(\phi-\theta).
\]
Expanding the sine gives
$d\sin\theta\cos\phi\le2\sin\phi\cos\theta$. Multiply by $d/4$
and use $d^2/4\ge d-1$. This yields
$(d-1)\sin\theta\cos\phi\le(d/2)\sin\phi\cos\theta$,
which gives the derivative sign.

For $d=2$ and $A\le1$ saturation still holds by \eqref{eq:floor}.
The normalized excess for the two powers is
$2(1-A\sin\theta)^2$, minimized at $\pi/2$. For $A\ge1$ the same
choice with coefficients of magnitude $\rho$ already gives zero.

\subsection{All minimizing pairs at a positive cap}\label{sec:pairclass}

Assume $d\ge3$ and $A>0$. Let $\theta$ be the solution of
\eqref{eq:angle}, $r=e^{\ii\theta}$ and $a=A|c|$. Consider any
minimizing pair. Use a sign change in one slot of each term if
needed to write its sum as $aP-aQ$.

\smallhead{Equality in the angle comparison}
In Section~\ref{sec:pair} the angle $|\arg Z|/d$ gives an error
no larger than that of the original pair. Hence this angle equals
$\theta$, and we have equality both for the squared norm and for
the correlation. In particular,
$R=\cos^d\theta>0$. Negate the factors of $Q$ in the even number
of slots where $\Real z_i<0$. All inequalities in the cosine
comparison are equalities. By strict concavity, the corrected
angles $x_i$ are all equal. Their common cosine is $\cos\theta$,
so all are $\theta$ or all are $-\theta$. In the second case
exchange $P,Q$ and negate one factor of each in the same slot.
This preserves $aP-aQ$ and changes the common relative phase
from $e^{-\ii\theta}$ to $e^{\ii\theta}$.

Write $p_i$ for the first direction in slot $i$. The second is
now $r p_i$. Since $0<d\theta<\pi$, $C=c(1-r^d)$ is nonzero.
Equality in the correlation bound gives
$\Real(C\prod_i p_i)=|C|$, hence $C\prod_i p_i=|C|$.
For any choice in \eqref{eq:pairphase}, $q_i=p_i/u$ thus defines
an element of $\mathcal T$. This yields the claimed representation.
Conversely, the construction of Section~\ref{sec:pair} gives
optimality at $u,ru$. Rotations in $\mathcal T$ preserve the
target, the norm and the coefficient bound.

\smallhead{The stabilizer of the difference}
Let $Y=a(u^{\otimes d}-(ru)^{\otimes d})$. Test a tensor against
$v=e_0+\ii e_1$ in every slot except $j$, using $\bar v$ there
and extending the pairing bilinearly. Write $F_j$ for this
functional. On a product of unit directions $p_i$ its value is
$(\prod_i p_i)/p_j^2$. Thus for the rotation $R_q$ by $q\in\mathcal T$,
\[
 F_j(R_qY)=q_j^{-2} F_j(Y),\qquad
 F_j(Y)=a u^{d-2}(1-r^{d-2})\ne0,
\]
since $0<(d-2)\theta<\pi$. A stabilizing rotation must have
$q_j^2=1$ in every slot. Conversely, signs of product one fix
every tensor.

\smallhead{The orbit in squared phases}
For any symmetric reference with this stabilizer, $R_qY=R_{q'}Y$
precisely when $q_i^2=(q_i')^2$ for all $i$.
The last $d-1$ squared phases determine the first. Any choice
lifts to $\mathcal T$ by taking square roots in the last slots
and fixing the first rotation by the product equation.
The resulting map from $\mathcal T$ onto $(S^1)^{d-1}$ is a
continuous surjection from a compact space to a Hausdorff space,
hence a quotient map. The orbit map therefore descends to a
continuous bijection from this torus onto the orbit, a homeomorphism
by compactness. Slot permutations permute the squared phases.
A symmetric tensor corresponds exactly to equal squares, whose
common value is a $d$th root of unity. This gives $d$ points.

\subsection{Uniqueness without a bound on the two coefficients}\label{sec:pairunique}

In the pair just found, both weights are nonzero and the two
factor lines are distinct in every slot. These conditions alone
give uniqueness for $d\ge3$, a special case of Kruskal's theorem
and its extension by Sidiropoulos and Bro, as stated in
\cite[Theorem~1]{lp}. Here is a direct proof.

Let $v_{it}$ denote the unit factors in such a decomposition,
$t=0,1$. Consider any second two-term decomposition with unit
factors $v'_{it}$. For distinct slots $i,j$, test the common
tensor against a product perpendicular to $v'_{i0}$ at $i$ and
to $v'_{j1}$ at $j$. In every other slot use a perpendicular to
the original term $1-t$. The test kills both competing terms
and, since a third slot exists, the original term $1-t$ as well.
The original term $t$ must also vanish under the test. Its
weight and all factors of the pairing outside $i,j$ are nonzero.
Thus $v_{it}$ lies on the line of $v'_{i0}$ or $v_{jt}$ on that
of $v'_{j1}$.

Each of $v'_{i0}$ and $v'_{j1}$ can match only one original line
in its slot. Together they must cover both labels $t$, so they
match different original terms. Let $h_s(i)$ denote the original term
matched by $v'_{is}$. For $\ell$ distinct from $i,j$, both
$h_0(i)$ and $h_0(j)$ differ from $h_1(\ell)$, so they agree
(Figure~\ref{fig:matching}). Thus $h_0,h_1$ give one permutation
for all slots. Reorder and adjust signs to match directions.
Testing against perpendiculars to the other term in every slot
recovers each weight. This proves Theorem~\ref{thm:small}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[chart]
 \node[plate,minimum width=25mm] (a) at (0,0) {$h_0(i)$};
 \node[block,minimum width=25mm] (b) at (4.6,0) {$h_1(\ell)$};
 \node[plate,minimum width=25mm] (c) at (9.2,0) {$h_0(j)$};
 \draw (a)--node[fill=white] {$\ne$} (b);
 \draw (b)--node[fill=white] {$\ne$} (c);
 \draw[dashed] (a.south)--++(0,-.48)-| (c.south);
 \node[fill=white] at (4.6,-.85) {same label};
\end{tikzpicture}
\caption{One permutation for all slots. For $i\ne j$ take a third
slot $\ell$. Each solid edge compares different competing terms
in distinct slots. Their labels must differ. With just two labels,
both ends must agree, as indicated by the dashed line.}
\label{fig:matching}
\end{figure}

\section{Rotated coordinates and interpolation}\label{sec:nodes}

From here on, assume $c\ne0$ and $2\le k<d$, and write
$\delta=\delta(Y)$. We will need two facts about the error.
The first controls alignment in each slot. For any two terms
of~\eqref{eq:gap}, we have
\begin{equation}\label{eq:across}
 |\langle v_{ij},v_{i\ell}^\perp\rangle|
 \le\sqrt{4\delta/\Gamma_{d,k}},\qquad \Gamma_{d,k}=\binom{d-2}{k-1}\ge1.
\end{equation}
Indeed, for the error tensor $E$ write $C_xE$ for contraction
in slot $i$ along $x$. The binomial lower bound for order $d-1$
gives $Q_E(x)=\norm{C_xE}_F^2-|c|^2 B_{d-1,k}\norm{x}^2\ge0$.
If $u$ is a unit factor of any term in this slot, contraction
along $u^\perp$ removes the term. The bound with one fewer term
gives $Q_E(u^\perp)\ge|c|^2\Gamma_{d,k}$. Since
$Q_E(u)+Q_E(u^\perp)=|c|^2(\Gamma_{d,k}+\delta)$, we have $Q_E(u)\le|c|^2\delta$.
Writing another factor as $v=a u+b u^\perp$, the parallelogram
identity gives $b^2 Q_E(u^\perp)\le2Q_E(v)+2a^2Q_E(u)$. This proves
\eqref{eq:across}, as in \cite[Section~5]{approximation}.

\subsection{An identity for the excess}

The second fact is an exact expansion of the excess by layers
in a rotated basis. For unit $u_i$ put $w_i=u_i^\perp$.
For $S\subseteq\{1,\ldots,d\}$ use $w_i$ in slots $i\in S$ and
$u_i$ elsewhere. The words of Hamming weight $m=|S|$ form layer
$m$, corresponding to moments of degree $m$ below.
Denote the coordinate of $Y/|c|$ on this word by
$Y_S$, and the corresponding coordinate of $T_d(c)/|c|$ by
\[
 \alpha_m=\Real\left(\frac c{|c|}\ii^m\prod_i z(u_i)\right)
 ,\qquad m=|S|.
\]
Then $\alpha_m^2+\alpha_{m+1}^2=1$ and
$\alpha_{m+2}=-\alpha_m$. Pascal's identity gives
\[
 \sum_{m=k}^d\binom dm\alpha_m^2
 =B_{d,k}+\binom{d-1}{k-1}\alpha_k^2.
\]
Expanding the squares in layers $m\ge k$ yields
\begin{equation}\label{eq:expansion}
 \delta=\sum_{|S|<k}(Y_S-\alpha_{|S|})^2
 +\binom{d-1}{k-1}\alpha_k^2
 +\sum_{|S|\ge k}(Y_S^2-2\alpha_{|S|}Y_S).
\end{equation}
The last sum contains cross terms of either sign. Our construction
will match all layers below $k$ exactly and set $\alpha_k=0$.
The first surviving cross term will come from layer $k+1$.

\smallhead{Two moments beyond interpolation}
For any distinct nodes set $P(X)=\prod_j(X-y_j)$, so
$D_j=P'(y_j)$. Define
\[
 L_j(X)=\frac{P(X)}{(X-y_j)D_j},\qquad
 p_m(y)=\sum_j\frac{y_j^m}{D_j}.
\]
For $0\le m,r<k$, interpolation gives
$\sum_j y_j^m [X^r]L_j(X)=\ind_{m=r}$.
Since $[X^{k-1}]L_j(X)=1/D_j$, we have $p_m(y)=0$ for $m<k-1$
and $p_{k-1}(y)=1$. For centered nodes we also have
\begin{equation}\label{eq:moments}
 p_k(y)=0,\qquad 2p_{k+1}(y)=\sum_j y_j^2 .
\end{equation}

To see this, let $p_m(I)$ use only the nodes indexed by $I$, also
restricting the products in the denominators to $I$. For $j\notin I$
the term indexed by $j$ cancels in
\[
 p_{m+1}(I\cup\{j\})-y_j p_m(I\cup\{j\})=p_m(I).
\]
The remaining terms lose the factor $y_i-y_j$ from their denominators.
With $r=|I|$ and $p_r(I\cup\{j\})=1$, applying this recurrence at
$m=r,r+1$ gives by induction from the empty set
\[
 p_r(I)=\sum_{i\in I}y_i,\qquad
 2p_{r+1}(I)=\left(\sum_{i\in I}y_i\right)^2+\sum_{i\in I}y_i^2 .
\]
Taking all nodes proves \eqref{eq:moments}.

\section{Symmetric powers attain the leading constant}\label{sec:upper}

Write $t=A^{-1/(k-1)}$ for $A>0$. To leave room for normalizing
the factors we interpolate at a scale $h$ slightly above $t$.
We will quantify the effect of this change on the excess.

Choose a common direction $u$ with
$c\,\ii^{k-1} z(u)^d=\pm|c|$, so $\alpha_k=0$.
Then $\alpha_{k-1}=\sigma\in\{1,-1\}$, $\alpha_{k+1}=-\sigma$
and $\alpha_{k-2}=\alpha_{k+2}=0$.

For $h>0$ and distinct centered nodes $y$, take the interpolation sum
\begin{equation}\label{eq:sample}
 \begin{aligned}
 \beta_j(h)&=\sum_{r=0}^{k-1}\alpha_r h^{k-1-r}[X^r]L_j(X),\\
 Y&=|c|h^{1-k}\sum_j\beta_j(h)(u+h y_j u^\perp)^{\otimes d}.
 \end{aligned}
\end{equation}
Since $\alpha_{k-2}=0$, the polynomial $\beta_j$ has no linear term.
Thus $\beta_j(h)=\sigma/D_j+h^2 R_j(h)$ for a polynomial $R_j$.

\smallhead{Checking the cap}
Suppose $|D_j|\ge1$ for all $j$. After normalizing the factors, the
coefficient $\lambda_j$ satisfies
\[
 h^{2(k-1)}\frac{|\lambda_j|^2}{|c|^2}
 =\beta_j(h)^2(1+h^2 y_j^2)^d
 =D_j^{-2}+h^2 Q_j(h)
\]
for a continuous function $Q_j$. For the leading term alone,
$h=t(1+t)$ suffices since $t(1+t)^2Q_j(h)\to0$. For the sharper
upper bound take
\[
 K_0=1+\sum_j|Q_j(0)|,\qquad h=t(1+K_0 t^2).
\]
For small $t>0$ we have $(1+K_0 t^2)^2Q_j(h)\le K_0$ for all $j$ by
continuity. Thus the squared expression above is at most
$1+K_0 t^2\le(1+K_0 t^2)^{2(k-1)}$, giving $|\lambda_j|\le A|c|$.

\smallhead{Computing the excess}
For $m=|S|$, the normalized coordinate is
$Y_S=h^{m-k+1}\sum_j\beta_j(h)y_j^m$. Interpolation gives
$Y_S=\alpha_m$ for $m<k$. For $m\ge k$ it gives
\[
 Y_S=h^{m-k+1}\left(\sigma p_m(y)+h^2\sum_j R_j(h)y_j^m\right).
\]
By \eqref{eq:moments} the moment at $m=k$ vanishes. Thus $Y_S^2$
is a continuous multiple of $h^4$ for all $m\ge k$. In the cross term
$-2\alpha_mY_S$ of \eqref{eq:expansion}, the phase vanishes at
$m=k,k+2$, while $m\ge k+3$ already supplies at least four powers of
$h$. At $m=k+1$ the leading contribution is
$2h^2p_{k+1}(y)=h^2\sum_j y_j^2$. Summing over words gives
\begin{equation}\label{eq:fourth}
 \delta(Y)=C_y h^2+h^4 r(h),\qquad
 C_y=\binom d{k+1}\sum_j y_j^2 ,
\end{equation}
with $r$ continuous at zero. Fix any distinct centered nodes and take
any path with $t\to0$ and $h/t\to1$. Then $h\to0$ and
$\delta(Y)/t^2=(h/t)^2(C_y+h^2r(h))\to C_y$.
The coefficient cap requires a separate check.

To meet the cap, take $y=y^*$ and $h=t(1+K_0 t^2)$ as above. Then
\[
 \frac{\delta(Y)-C_y t^2}{t^4}
 =(2K_0+K_0^2t^2)C_y+(1+K_0 t^2)^4 r(h)
\]
is bounded above near zero, proving the upper estimate in
Theorem~\ref{thm:coefficients}. A matching leading term for arbitrary
products requires a separate lower bound.

\section{Why independent factors give the same constant}\label{sec:profile}

Consider any sequence of sums \eqref{eq:gap} with
$A\to\infty$, $|\lambda_j|\le A|c|$ and $\delta/t^2\le M_0$ for
some fixed $M_0\ge0$, where $t=A^{-1/(k-1)}$. We suppress the
sequence index. The task is to find a single tuple of nodes in the
limit, although the $d$ slots may use different factors.

\subsection{A centered coordinate in each slot}

Choose a unit vector $u_i$ by the rule
\[
 \sum_j z(v_{ij})^2=\left|\sum_j z(v_{ij})^2\right|z(u_i)^2 .
\]
Either square root works, and for a zero sum any $u_i$ works.
Squaring makes the choice of line insensitive to signs of the factors.
Write $\overline{z(u_i)}z(v_{ij})=p_{ij}+\ii r_{ij}$. Suppress
$i$ for one slot. Taking imaginary and real parts gives
$\sum_j p_j r_j=0$ and $\sum_j p_j^2\ge k/2$. Thus by \eqref{eq:across}
\[
 \tfrac k2 r_j^2\le
 r_j^2\sum_\ell p_\ell^2+p_j^2\sum_\ell r_\ell^2
 =\sum_\ell(p_j r_\ell-r_j p_\ell)^2\le4kM_0t^2.
\]
Eventually $r_{ij}^2\le8M_0t^2\le1/2$ and $p_{ij}^2\ge1/2$. Set
\[
 x_{ij}=\frac{r_{ij}}{t p_{ij}},\qquad
 b_j=\frac{\lambda_j}{A|c|}\prod_i p_{ij},\qquad
 M_S=\sum_j b_j\prod_{i\in S}x_{ij}.
\]
We have $|x_{ij}|\le\sqrt{16M_0}$ and $|b_j|\le1$. In the frames
just chosen,
\begin{equation}\label{eq:chart}
 t^{k-1} Y_S=t^{|S|}M_S,\qquad
 \sum_j\frac{x_{ij}}{1+t^2x_{ij}^2}=0,\qquad
 \frac{|\lambda_j|}{A|c|}=|b_j|\prod_i\sqrt{1+t^2x_{ij}^2}.
\end{equation}
The first equality expands the products. The others use
$p_{ij}^2=1/(1+t^2x_{ij}^2)$ and the vanishing imaginary part above.

\subsection{An estimate continuous at zero}

The layer-$k$ cross terms in \eqref{eq:expansion} contain only one
explicit power of $t$. Collect them before dividing by $t^2$.
Put $D=\sum_{|S|=k} M_S$ and define
\[
 H(t,u,b,x)=-2\sum_{|S|>k}\alpha_{|S|}t^{|S|-k-1}M_S-2D^2.
\]
All exponents are nonnegative. In \eqref{eq:expansion}, drop $Y_S^2$ for $|S|\ge k$ and
use $\binom{d-1}{k-1}\ge1$. Completing the square
\[
 \alpha_k^2-2t\alpha_k D=
 \tfrac12\alpha_k^2+\tfrac12(\alpha_k-2tD)^2-2t^2D^2
\]
then gives
\begin{equation}\label{eq:estimate}
 \sum_{|S|<k}(Y_S-\alpha_{|S|})^2
 +\tfrac12\alpha_k^2+t^2 H(t,u,b,x)\le\delta .
\end{equation}

Pass to a subsequence on which $u,b,x$ converge. Write $u,b,x$ also
for their limits when evaluating expressions at $t=0$.
The rows of the limiting array satisfy $\sum_j x_{ij}=0$ by
\eqref{eq:chart}. Since $H$ is continuous and $\delta\le M_0t^2$,
\eqref{eq:estimate} gives $\alpha_k\to0$ and $Y_S-\alpha_{|S|}\to0$
for $|S|<k$. Thus $\alpha_{k-1}\to\sigma$ for some
$\sigma\in\{1,-1\}$. Using $M_S=t^{k-1-|S|}Y_S$ for these layers
gives the limiting equations
\begin{equation}\label{eq:match}
 M_S=\sum_j b_j\prod_{i\in S}x_{ij}=
 \begin{cases}
 0&|S|<k-1,\\
 \sigma&|S|=k-1.
 \end{cases}
\end{equation}

\subsection{One tuple of nodes for all slots}

Fix a term $j$ and an injection $f$ from the $k$ terms to the $d$
slots. Take $S=\{f(\ell):\ell\ne j\}$. In $M_S$, replacing
$x_{is}$ by $x_{is}-z_i$ for arbitrary real $z_i$ leaves the value
unchanged. Indeed, expansion adds only multiples of moments on
proper subsets, which vanish by \eqref{eq:match}. Choose
$z_{f(\ell)}=x_{f(\ell),\ell}$ for $\ell\ne j$. Only term $j$ survives,
so
\[
 b_j\prod_{\ell\ne j}
    (x_{f(\ell),j}-x_{f(\ell),\ell})=\sigma.
\]
In particular every factor is nonzero.

Take $i\ne r$ and $j\ne\ell$. Choose $f(\ell)=i$, $f(j)=r$,
extending to the other $k-2$ terms since $d\ge k$.
As Figure~\ref{fig:swap} illustrates, exchanging these two images
changes just one factor in the product. Cancelling the common factors
gives $x_{ij}-x_{i\ell}=x_{rj}-x_{r\ell}$. Sum over $\ell$.
Row centering now gives $x_{ij}=x_{rj}$. Write this common value as
$y_j$. These nodes are distinct and centered, and
$b_j=\sigma/D_j(y)$. Since $|b_j|\le1$, sorting gives a feasible
tuple for \eqref{eq:nodes}.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[chart]
 \node[mute,anchor=east] at (0,.85) {term};
 \node[mute,anchor=east] at (0,0) {first assignment};
 \node[mute,anchor=east] at (0,-1.1) {after exchange};
 \foreach \x/\lab in {1/j,3/\ell,6.1/{s\ne j,\ell}}{
  \node at (\x,.85) {$\lab$};
 }
 \node[probe,minimum width=14mm] at (1,0) {$r$};
 \node[probe,minimum width=14mm] at (1,-1.1) {$i$};
 \node[block,minimum width=14mm] at (3,0) {$i$};
 \node[block,minimum width=14mm] at (3,-1.1) {$r$};
 \foreach \y in {0,-1.1}
   \node[plate,minimum width=34mm] at (6.1,\y) {$f(s)$};
 \draw[flowarrow] (1.68,-.16)--(2.32,-.91);
 \draw[flowarrow] (2.32,-.16)--(1.68,-.91);
 \node[mute] at (10,.85) {factor for $\ell$};
 \node at (10,0) {$x_{ij}-x_{i\ell}$};
 \node at (10,-1.1) {$x_{rj}-x_{r\ell}$};
\end{tikzpicture}
\caption{Exchanging two slot assignments in an injection.
The boxes contain slot indices. The product for term $j$ omits its
own dashed box. The arrows exchange slots $i$ and $r$, leaving the
assignments for the other $k-2$ terms unchanged. Only the shaded
slot contributes a changed factor, shown at right.}
\label{fig:swap}
\end{figure}

\smallhead{The lower bound}
At the limit, $M_S=\sigma p_{|S|}(y)$. By \eqref{eq:moments} the
moments in layer $k$ vanish, so $D=0$. In layer $k+1$ they are
$\sigma\sum_j y_j^2/2$. Since $\alpha_{k+1}\to-\sigma$, we obtain
\[
 H(0,u,b,x)=\binom d{k+1}\sum_j y_j^2
 \ \ge\ \binom d{k+1}V_k .
\]
By \eqref{eq:estimate}, $H(0,u,b,x)\le M_0$. Thus for any
$0\le M_0<\binom d{k+1}V_k$ there cannot be a sequence of minimizers with
$A\to\infty$ and $G(A)/t^2\le M_0$. Together with $G\le G^{\rm sym}$
and Section~\ref{sec:upper}, this proves both limits in
Theorem~\ref{thm:coefficients}.

\begin{theorem}[Limiting coefficients]\label{thm:ratios}
We have $G^{\rm sym}(A)/G(A)\to1$. For any sequence of sums
\eqref{eq:gap} satisfying $|\lambda_j|\le A|c|$ with $A\to\infty$
and $\delta(Y)/G(A)\to1$, one can relabel the terms at each step so that
\[
 \frac{|\lambda_j|}{A|c|}\longrightarrow\frac1{|D_j(y^*)|}
 \qquad(0\le j<k).
\]
\end{theorem}
\begin{proof}
The common scaled limit is positive, which gives the first claim and
$\delta/t^2\to\binom d{k+1}V_k$ under the stated hypotheses.
On every convergent subsequence of the bounded variables above,
\eqref{eq:estimate} now gives $\sum_j y_j^2\le V_k$.
The uniqueness in \cite[Lemma~2.1]{nodes} identifies $y$ up to permutation, and the last
identity in \eqref{eq:chart} gives limiting ratios $|b_j|=1/|D_j(y)|$.

At each step minimize the maximum discrepancy from the claimed tuple
over all permutations. If this minimum stayed above a positive
threshold along a subsequence, take a further subsequence with
convergent $u,b,x$. The limiting nodes give a fixed permutation
along this subsequence with discrepancy tending to zero, a contradiction.
\end{proof}

Combining Theorem~\ref{thm:ratios} with the two-node tuple,
the Chebyshev and Jacobi formulas and the endpoint limit
\cite[Proposition~2.2 and Theorems~3.2, 4.1 and~6.1]{nodes}
proves Theorem~\ref{thm:profile}.

\subsection{A fourth-order lower bound}\label{sec:rate}

To match the remainder in \eqref{eq:fourth}, keep the squares on
the left of \eqref{eq:estimate}. They control the error made by
replacing the current coordinates with feasible nodes.
Put $C=\binom d{k+1}V_k$. If the lower estimate in
Theorem~\ref{thm:coefficients} failed, we could choose $A_N\ge N$
for $N=1,2,\ldots$ with
\[
 G(A_N)<Ct_N^2-Nt_N^4,\qquad t_N=A_N^{-1/(k-1)}.
\]
Take minimizers and pass to a subsequence with convergent $u,b,x$
as above, using $M_0=C$. Drop the subscript $N$ and use the current
values of these variables. Define
\[
 e^2=\sum_{|S|<k}(Y_S-\alpha_{|S|})^2+\tfrac12\alpha_k^2,\qquad
 e\ge0,\qquad s=e+t^2 .
\]
By \eqref{eq:estimate}, $s\to0$. Completing the square in $e$ will
turn an $O(s)$ error in $H$ into an $O(t^4)$ loss in the lower bound.
For convergent quantities write $f\equiv g$ if $f-g=O(s)$.
Finite sums and products preserve this relation by boundedness.
Factors with nonzero limit cancel.

\smallhead{Perturbing the moment equations}
We have $\alpha_k\equiv0$. Also $\alpha_{k-1}\equiv\sigma$ follows from
$(\alpha_{k-1}-\sigma)(\alpha_{k-1}+\sigma)=-\alpha_k^2$
and $\alpha_{k-1}+\sigma\to2\sigma$. For $|S|<k$ we have
$Y_S\equiv\alpha_{|S|}$. Hence \eqref{eq:match} holds with
$\equiv$ replacing equality. Indeed, in layer $k-2$ the factor
$t$ in $M_S=tY_S$ multiplies a quantity congruent to
$\alpha_{k-2}=-\alpha_k\equiv0$. Lower layers have at least
two factors of $t$. Also \eqref{eq:chart} gives
$\sum_j x_{ij}=\sum_j t^2x_{ij}^3/(1+t^2x_{ij}^2)\equiv0$.

The shift isolating term $j$ adds only bounded multiples of
moments on proper subsets. Thus for any injection $f$,
\begin{equation}\label{eq:almostnodes}
 b_j\prod_{\ell\ne j}
    (x_{f(\ell),j}-x_{f(\ell),\ell})\equiv\sigma .
\end{equation}
For the two assignments of Figure~\ref{fig:swap}, write this as
$P\Delta_i\equiv\sigma$ and $P\Delta_r\equiv\sigma$, with
$\Delta_i=x_{ij}-x_{i\ell}$. Multiply by $\Delta_r$ and
$\Delta_i$, respectively. The left sides agree, so
$\sigma\Delta_r\equiv\sigma\Delta_i$. Since $\sigma=\pm1$,
$\Delta_i\equiv\Delta_r$. Summing over $\ell$ and using the row sums
shows $x_{ij}\equiv y_j$ for $y_j=x_{1j}-k^{-1}\sum_\ell x_{1\ell}$.

\smallhead{Restoring feasibility}
We have $\sum_j y_j=0$ and $b_jD_j(y)\equiv\sigma$.
Since $|b_j|\le1$, there is a common $K\ge0$ with
$|D_j(y)|\ge1-Ks$ eventually. Set $z=(1+2Ks)y$. Once $Ks\le1/2$,
\[
 |D_j(z)|\ge(1+2Ks)^{k-1}(1-Ks)\ge(1+2Ks)(1-Ks)\ge1.
\]
Thus $x_{ij}\equiv z_j$ and \eqref{eq:almostnodes} gives
$b_jD_j(z)\equiv\sigma$, so $b_j\equiv\sigma/D_j(z)$.

In $H$ we can now replace $M_S$ by $\sigma p_{|S|}(z)$ modulo
$O(s)$. By \eqref{eq:moments} the layer-$k$ contribution vanishes
to this accuracy. Layer $k+1$ uses $\alpha_{k+1}\equiv-\sigma$,
layer $k+2$ uses $\alpha_{k+2}\equiv0$ and higher layers carry
at least $t^2$. Thus $H\equiv\binom d{k+1}\sum_j z_j^2$.
The latter quantity is at least $C$ by \cite[Lemma~2.1]{nodes}.
For some $L\ge0$ we therefore obtain from \eqref{eq:estimate}
\begin{equation}\label{eq:fourthlower}
 \delta\ge e^2+t^2\big(C-L(e+t^2)\big)
 \ge Ct^2-(L+L^2/4)t^4 ,
\end{equation}
by completing the square in $e$. Along this subsequence $L$ is fixed
and $N$ eventually exceeds $L+L^2/4$, contradicting the choice of
$A_N$. Together with Section~\ref{sec:upper} this
proves Theorem~\ref{thm:coefficients}.

\section{Exact alignment at a finite cap}\label{sec:alignment}

From now through Section~\ref{sec:quartic}, fix $2\le k<d$ and put
$n=k-1$, $M=\binom d{n+2}$, $V=V_k$ and $t=A^{-1/n}$.
Thus the leading coefficient in Theorem~\ref{thm:coefficients} is $C=MV$. We use
the normalized coordinates of \eqref{eq:expansion}. A slope is the
ratio of the perpendicular to the parallel coordinate of a factor
in its slot frame. In \eqref{eq:chart} that slope is $t x_{ij}$.

\begin{theorem}[Alignment of the slots]\label{thm:alignment}
For fixed $c\ne0$ and all sufficiently large $A$, every minimizing decomposition
in \eqref{eq:gap} under the cap admits frames in which
$x_{ij}=x_j$ for all $i$, with $\sum_j x_j=0$. In particular,
$G(A)=G^{\rm sym}(A)$. Along any sequence of such minimizers with
$A\to\infty$, we can pass to a subsequence, relabel and choose
these frames so that
\[
 x_j\longrightarrow y_j^*,\qquad
 b_j\longrightarrow 1/D_j(y^*),\qquad
 \alpha_n\longrightarrow1,\qquad Y_S-\alpha_{|S|}\longrightarrow0
 \quad(|S|\le n).
\]
\end{theorem}

\subsection{Detecting differences between slots}

Take a sequence of actual minima with $A\to\infty$. By
Theorem~\ref{thm:coefficients}, $\delta/t^2\to MV$. Apply
Section~\ref{sec:profile}, keeping the factors that give
\eqref{eq:chart}. Pass to a subsequence along which the frames
converge, the low errors tend to zero and
$\alpha_n\to\sigma\in\{1,-1\}$.
The common limiting tuple attains $V$, since the lower estimate
in that section bounds its squared norm by $V$. Relabel so that
$x_{ij}\to y_j^*$ and $b_j\to\sigma/D_j(y^*)$.

For a family indexed by subsets use a bar with subscript $m$ for
the mean over $|S|=m$. Set
\begin{equation}\label{eq:variance}
 \begin{aligned}
 w^2&=\sum_S(Y_S-\overline Y_{|S|})^2,\qquad w\ge0,\\
 \sum_S(Y_S-\alpha_{|S|})^2
 &=w^2+\sum_{m=0}^d\binom dm(\overline Y_m-\alpha_m)^2 .
 \end{aligned}
\end{equation}
The cross term vanishes on each layer. We have $w\to0$ since the
low errors vanish and $Y_S=t^{|S|-n}M_S\to0$ above degree $n$.
For $|S|=|S'|=m\le n$, $|M_S-M_{S'}|\le2t^{n-m}w$.

Fix two different slots $i,r$, and write $\Delta_j=x_{ij}-x_{rj}$.
We claim $\Delta_j=O(w)$. To compare terms $j\ne a$, assign each
of the other $k-2$ terms $\ell$ to a distinct slot $f(\ell)$
outside $\{i,r\}$ and set
\[
 W_q=b_q\prod_{\ell\ne j,a}
                (x_{f(\ell),q}-x_{f(\ell),\ell}).
\]
Expand $\sum_q W_q\Delta_q$. Each subset of the assigned slots
gives a bounded multiple of a moment difference obtained by adding
$i$ or $r$ to that subset. The degrees are at most $n$, so the sum
is $O(w)$. Only terms $j,a$ survive in the unexpanded product. Thus
\[
 C_a\Delta_j-D_a'\Delta_a=O(w),\qquad
 C_a=(y_j^*-y_a^*)W_j,\qquad D_a'=(y_a^*-y_j^*)W_a .
\]
Both coefficients tend to $\sigma$. Include $a=j$ by setting
$C_j=D_j'=\sigma$. Subtracting the two centering equations of
\eqref{eq:chart} gives
\[
 \sum_a L_a\Delta_a=0,\qquad
 L_a=\frac{1-t^2x_{ia}x_{ra}}
 {(1+t^2x_{ia}^2)(1+t^2x_{ra}^2)}\longrightarrow1.
\]
Multiply each pair estimate by $L_a/D_a'$ and sum over $a$.
Centering cancels $\sum_a L_a\Delta_a$. The coefficient of
$\Delta_j$ tends to $k$, proving the claim. For $k=2$ the
isolating product is empty and the same argument applies.

\subsection{Preserving the low moments and restoring feasibility}

Write $y_j=d^{-1}\sum_i x_{ij}$. Then $x_{ij}-y_j=O(w)$, and the
deviations sum to zero over $i$. Averaging the expanded products
gives
\[
 \overline M_m=\sum_j b_j y_j^m+O(w^2),\qquad
 \prod_i(1+t^2x_{ij}^2)=(1+t^2 y_j^2)^d+O(w^2).
\]
Indeed, in a product on a nonempty $S$ the linear part of the first
expansion for term $j$ is $b_j y_j^{m-1}\sum_{i\in S}(x_{ij}-y_j)$.
Each slot occurs equally often. The linear part of the second
expansion is again a constant times the sum of the deviations.
All remaining nonconstant terms contain at least two deviations.

Replacing products by their means to this precision alone would
leave negative powers of $t$ in the lowest layers. Figure~\ref{fig:repair}
shows where we need exact interpolation and where an estimate suffices.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[chart]
\node[plate,minimum width=36mm] (old) at (0,0) {slot slopes $t x_{ij}$\\scaled weights $b_j$};
\node[plate,minimum width=38mm] (avg) at (5,0) {mean slopes $t y_j$\\layer averages $\overline M_m$};
\node[block,minimum width=42mm] (new) at (10.4,0) {common slopes $t Z_j$\\scaled weights $B_j$};
\draw[flowarrow] (old) -- node[above,font=\footnotesize] {average} (avg);
\draw[flowarrow] (avg) -- node[above,font=\footnotesize] {dilate} (new);
\node[plate,minimum width=58mm] (low) at (1.1,-1.82)
 {$0\le m\le n$\\$Y'_m=\overline Y_m$};
\node[probe,minimum width=58mm] (high) at (9.6,-1.82)
 {$n<m\le d$\\$Y'_m=\overline Y_m+O(t^{m-n}w^2)$};
\draw[flowarrow] (new.south) -- ++(0,-.28) -| (low.north);
\draw[flowarrow] (new.south) -- ++(0,-.28) -| (high.north);
\node[mute] at (5.36,-1.82) {layer means};
\end{tikzpicture}
\caption{From capped products to feasible symmetric powers along a
convergent subsequence of minimizers. The middle box records separate
averages of slopes over slots and moments within layers. At the
dilated nodes, \eqref{eq:dilate} recomputes the weights to match the
original layer means for $m\le n$ (solid). Changes in higher layers
(dashed) carry a factor of $t$ and cost
$O(t w^2)$ against a saving of $w^2$ in \eqref{eq:variance}.}
\label{fig:repair}
\end{figure}

Let $\ell_{jm}(y)$ be $[X^m]L_j$ for the Lagrange basis at $y$.
The nodes are eventually distinct. For $\rho>0$ set
\begin{equation}\label{eq:dilate}
 N_j(\rho)=\sum_{m=0}^n\overline M_m\,\ell_{jm}(y)\rho^{n-m},
 \qquad B_j=\rho^{-n}N_j(\rho),\qquad Z_j=\rho y_j .
\end{equation}
Interpolation gives $\sum_j B_j Z_j^m=\overline M_m$ for $m\le n$
since $\sum_j y_j^m\ell_{jr}=\ind_{m=r}$. Boundedness of the
$\ell_{jr}$ near $y^*$ gives $N_j(1)=b_j+O(w^2)$. For some $K\ge0$,
the squared normalization estimate and the original cap imply
\[
 P_j(1)\le1+K w^2,\qquad P_j(\rho)=N_j(\rho)^2(1+t^2\rho^2 y_j^2)^d.
\]
Choose $\rho=1+(K+1)w^2$. We claim
$P_j(\rho)-P_j(1)=w^2 o(1)$. For every fixed positive integer $p$,
$\rho^p-1=(K+1)w^2\sum_{\ell=0}^{p-1}\rho^\ell$. In $N_j$ these
differences occur only with $\overline M_m\to0$ for $m<n$.
In the other factor every such difference comes with $t^2$.
The claim follows by boundedness, including indices where $w=0$.
Eventually $P_j(\rho)\le\rho\le\rho^{2n}$. Dividing by $\rho^{2n}$
gives the required squared cap. Moreover $B_j=b_j+O(w^2)$ and
$Z_j=y_j+O(w^2)$.

Choose a common frame $u$ with $z(u)^d=\prod_i z(u_i)$, preserving
the $\alpha_m$. Take powers of $(u+t Z_j u^\perp)/\sqrt{1+t^2 Z_j^2}$
with signed coefficients $A|c|B_j(1+t^2 Z_j^2)^{d/2}$.
Their sum has normalized coordinates $Y'_m=t^{m-n}\sum_j B_j Z_j^m$.
Through degree $n$ these equal $\overline Y_m$. For $m>n$ the
change from $\overline Y_m$ is $O(t^{m-n}w^2)$ by the averaged
moment estimate. The high means and target values are bounded.
Equation~\eqref{eq:variance} now bounds the change in excess by
$-w^2+O(tw^2)$. Minimality forces $w=0$ eventually. Our bound on
$\Delta_j$ yields exact equality across slots, and the feasible
powers attain the same minimum.

\subsection{Centering the common slopes}

To finish the proof of Theorem~\ref{thm:alignment}, we change frames
so the common scaled slopes have arithmetic mean zero in place of
the centering condition in \eqref{eq:chart}. Rotating all frames
by the direction of $(1,ta)$ replaces $x_j$ by
\[
 x'_j=\frac{x_j-a}{1+t^2a x_j}.
\]
On $[-1,1]$ the denominators are eventually positive. The sum of
the new slopes tends to $k$ at $-1$ and to $-k$ at $1$. Choose a
zero of that sum. Then $a$ is a weighted mean of the $x_j$ with
weights $(1+t^2a x_j)^{-1}\to1$, so $a\to0$. Each $b_j$ acquires
a factor $((1+t^2a x_j)/\sqrt{1+t^2a^2})^d\to1$.
If $\sigma=-1$, reverse one frame. This changes the signs of
all $b_j$ and $\alpha_m$ and preserves the slopes. The low errors
still tend to zero. Indeed the old coordinates converge to the
truncation, the additional rotation tends to the identity and a
frame reversal only negates all coordinates. This proves the
subsequence assertion. Exceptions to alignment or to equality of
the minima at arbitrarily large caps would give a sequence
contradicting the same argument. \hfill$\square$

\section{The analytic family of optimal decompositions}\label{sec:branch}

Once the slopes agree, do the nodes and weights have any remaining
freedom? We will use as coordinates the errors on the low layers.
This removes the negative powers of $t$ from the optimization problem.

\begin{theorem}[Common parameters]\label{thm:branch}
There are functions $y,b$ with values in $\RR^k$ and a scalar
function $F$, all real analytic near zero and depending only on
$d,k$, such that
\[
 y(0)=y^*,\qquad b_j(0)=1/D_j(y^*),\qquad F(0)=0 .
\]
For all sufficiently large $A$, uniformly for $c\ne0$, put $s=t^2$.
Then $G(A)=G^{\rm sym}(A)=F(s)$. In every optimal decomposition,
after relabeling, one can choose frames with $\alpha_n=1$ in which
the slopes are $t y_j(s)$ in every slot and the scaled signed weights
in \eqref{eq:chart} are $b_j(s)$. The nodes are strictly decreasing,
\[
 y_{n-j}(s)=-y_j(s),\qquad b_{n-j}(s)=(-1)^n b_j(s).
\]
Exactly the indices $0<j<n$ attain the cap if $k\ge3$.
Both indices attain it if $k=2$.
\end{theorem}

\subsection{Regular coordinates}

Use $p=\alpha_{n+1}$ as phase coordinate, taking
$\alpha_n=\sqrt{1-p^2}$ and $\alpha_{m+2}=-\alpha_m$.
For any such pair we can take a common frame with
$z(u)^d=(\alpha_n-\ii p)|c|/(c\,\ii^n)$.
Let $x=(y,v)$ with $v=(\epsilon_0,\ldots,\epsilon_n,p)$,
where $y$ is initially centered. Work near $x_*=(y^*,0)$ and
$t=0$. Write $f_m=\alpha_m+\epsilon_m$ for $m\le n$. Prescribing
$Y_m=f_m$ on these layers is equivalent, for $t\ne0$, to
\begin{equation}\label{eq:regular}
 b_j=\sum_{m=0}^n t^{n-m} f_m\ell_{jm}(y)
      =\frac{f_n}{D_j(y)}+t r_j .
\end{equation}
Indeed, the required moments $\sum_j b_j y_j^m=t^{n-m}f_m$
determine $b$ by interpolation. The functions $\ell_{jm}$ are
analytic here, being polynomial coefficients divided by nonzero
node differences. Thus $b_j$ and $r_j$ are analytic. Centering and
\eqref{eq:moments} make $Y_m=t^2 H_m$ on every higher layer, with
\[
 H_{n+1}=\sum_j r_j y_j^{n+1},\qquad
 H_m=t^{m-n-2}\sum_j b_j y_j^m\quad(m\ge n+2).
\]
The squared cap constraints and the excess become
\[
 \begin{aligned}
 g_j(t,x)&=\tfrac12\big(1-b_j^2(1+t^2 y_j^2)^d\big)\ge0,\\
 \delta&=Q(v)+t^2 L(t,x),\\
 Q(v)&=\sum_{m=0}^n\binom dm\epsilon_m^2+\binom{d-1}n p^2,\\
 L(t,x)&=\sum_{m=n+1}^d\binom dm(t^2 H_m^2-2\alpha_m H_m).
 \end{aligned}
\]
The cost identity is \eqref{eq:expansion}. Conversely, for $t>0$
every such feasible point gives a power sum by the common-frame
construction of Section~\ref{sec:alignment}, using slopes $t y_j$
and weights from \eqref{eq:regular}. The aligned minimizers in
Theorem~\ref{thm:alignment} yield these coordinates along the
stated subsequence, with $\epsilon_m$ read off from any word of
layer $m\le n$.

We want to differentiate in all $k$ node coordinates. Write
$\bar y=k^{-1}\sum_j y_j$ and $\tilde y=y-\bar y\ind$, where $\ind$
is the all-ones vector. Use $\tilde y$ in the interpolation, layer
and constraint formulas and add $Mk\bar y^2$ to $L$. Projecting to
$\tilde y$ now preserves every constraint and reduces the extended
cost by $t^2Mk\bar y^2$.

The coefficient of the penalty restores exactly the missing
squared norm. At $t=0$, $v=0$, \eqref{eq:moments} gives
$H_{n+2}=\tfrac12\norm{\tilde y}^2$. Since $\alpha_{n+1}=0$,
$\alpha_{n+2}=-1$ and $D_j(\tilde y)=D_j(y)$, for arbitrary
distinct nodes we get
\[
 L(0,y,0)=M(\norm{\tilde y}^2+k\bar y^2)=M\norm y^2,\qquad
 g_j(0,y,0)=\tfrac12(1-D_j(y)^{-2}).
\]
Thus the quadratic estimate below applies also to variations
with nonzero mean.

\subsection{Which constraints determine the minimum?}

At $x_*$ the tight constraints are exactly the interior ones for
$k\ge3$. For $k=2$ both are tight and their node derivatives agree.
Use the relaxed inequalities $\Gamma\ge0$, where
\begin{equation}\label{eq:reduced}
 \Gamma=(g_j)_{0<j<n}\quad(k\ge3),\qquad
 \Gamma=(g_0+g_1)\quad(k=2).
\end{equation}
We recover the omitted inequalities by continuity and reflection.

At a tight index $i$ the node differential at $(0,x_*)$ is
\[
 A_i h=\sum_{j\ne i}\frac{h_i-h_j}{y_i^*-y_j^*}.
\]
Indeed, $\tfrac12(1-u^{-2})\le\log|u|$ for nonzero $u$ by
$\log v\le v-1$ at $v=u^{-2}$. Equality holds at $|u|=1$.
The inequality $\log t\le t-1$ applied to each ratio of gaps gives
$g_i(0,y^*+h,0)\le A_i h$ for small $h$, with equality at zero.
Differentiability proves the formula.

We need multipliers $\eta_i$ positive exactly at the tight indices
and zero elsewhere such that
\begin{equation}\label{eq:mult}
 \sum_i\eta_i A_i h=\sum_i s_i(y^*,\eta)h_i=2M y^*\cdot h .
\end{equation}
Use the displayed expression for $A_i$ at every index and put $s_i(y,\eta)=\sum_{j\ne i}(\eta_i+\eta_j)/(y_i-y_j)$.
The certificates in \cite[Sections~3 and~5]{nodes} give
$s_i(y^*,\mu)=\rho y_i^*$ with $\rho>0$, so we take
$\eta=(2M/\rho)\mu$. For even $k\ge4$, strict positivity in the
interior follows from the alternating signs of the primitive and
the nodal derivative at each root. For odd $k>3$ the Chebyshev multipliers
are strictly positive there because
$\sin(i\pi/n)\ge\sin(\pi/n)>2/n$, by the strict chord bound on
$(0,\pi/2)$. For $k=3$ take $(0,2M,0)$, and for $k=2$ take
$(M/2,M/2)$, using \cite[Proposition~2.2]{nodes}.

Let $\mu_*$ be the positive vector for \eqref{eq:reduced} obtained
by retaining the interior multipliers, or the single multiplier
$M/2$ for the sum when $k=2$. Set
$\mathcal L(t,x,\mu)=L(t,x)-\mu\cdot\Gamma(t,x)$.
By \eqref{eq:mult} and the supporting inequalities,
\[
 \mathcal L(0,(y^*+h,0),\mu_*)-\mathcal L(0,x_*,\mu_*)
 \ge M\norm h^2 .
\]
Taking first and second derivatives along lines shows that the
node gradient vanishes and the node Hessian is positive definite.

The node differentials of $\Gamma$ are independent. Indeed,
extend the coefficients of a vanishing linear combination to
$\beta_i$ by zeros at the endpoints or, when $k=2$, by copying
the coefficient of the sum to both indices. Then
$s_i(y^*,\beta)=0$ for every $i$. Interpolate
$P(y_i^*)=\beta_i D_i(y^*)$ in degree at most $n$. The derivative
identity $P'(y_i^*)=D_i(y^*)s_i(y^*,\beta)$ from differentiating
the Lagrange interpolant gives $P'(y_i^*)=0$
for every $i$, so $P$ is constant. For $k\ge3$ its endpoint
values are zero. For $k=2$ they are opposites. In either case
$P=0$ and all coefficients vanish.

\subsection{Stationarity and strict comparison}

Solve the analytic equations
\begin{equation}\label{eq:branch}
 \Gamma=0,\qquad D_y\mathcal L=0,\qquad
 D_v Q+t^2D_v\mathcal L=0
\end{equation}
near $(0,x_*,\mu_*)$. For a vector $(u,w,\beta)$ in the kernel
of the derivative with respect to $(y,v,\mu)$, the last equation
forces $w=0$ by positive definiteness of $D^2 Q$. The first gives
$D_y\Gamma\,u=0$. Test the second against $u$ to get
$D_y^2\mathcal L[u,u]=0$ and hence $u=0$. Row independence then
gives $\beta=0$. This square derivative is invertible. Applying
the analytic inverse function theorem with $t$ kept as a first
coordinate gives an analytic solution $(x(t),\mu(t))$ through
$(x_*,\mu_*)$. The multipliers remain positive.

To compare with all nearby feasible points, consider
\[
 J(t,x)=Q(v)+t^2\mathcal L(t,x,\mu(t)).
\]
Its $x$-Hessian is positive definite for small $t\ne0$ in a
fixed neighborhood of $x_*$. To see the uniformity, take any
unit direction. If it has a nonzero $v$ component, the Hessian
of $J$ in that direction is positive already at $(0,x_*)$,
and stays positive for nearby parameters and directions. In
a purely nodal direction the Hessian of $\mathcal L$ is positive
there and stays positive nearby, while the Hessian of $Q$ is
everywhere nonnegative. Compactness of the unit sphere gives a
common neighborhood. In a smaller ball, restrict $J$ to the segment
from $x(t)$ to any other point. The initial derivative is zero
by \eqref{eq:branch}, and the second derivative is positive.
Two applications of the mean value theorem give a strict increase.
Since $J$ bounds the cost below at every point with $\Gamma\ge0$
and agrees with it on the branch, this proves strict minimality
even for the relaxed problem.

\subsection{Reflection and analyticity in the squared step}

For small $t\ne0$ the centered projection remains in the comparison
neighborhood and satisfies the same reduced constraints. A nonzero
mean would save $t^2Mk\bar y^2>0$ under projection, contradicting
strict minimality. Hence the branch is centered. The following
changes, each accompanied by $t\mapsto-t$, preserve the cost and
the reduced equalities. The first fixes the nodes and the second
fixes the low errors and the phase.
\[
 \begin{aligned}
 (y,\epsilon,p)&\longmapsto
     (y,((-1)^{n-m}\epsilon_m)_m,-p),\\
 (y,\epsilon,p)&\longmapsto
     ((-y_{n-j})_j,\epsilon,p).
 \end{aligned}
\]
Under the first change $\alpha_m$ acquires the sign $(-1)^{n-m}$,
so \eqref{eq:regular} leaves $b$ unchanged. Under the second,
the low moments determine the transformed weights as
$((-1)^n b_{n-j})_j$. Thus the first change multiplies the high
layers by the same signs as their targets and the second preserves
them. The constraints are unchanged or reversed, respectively.
The identities for $L$ extend to $t=0$ by continuity.

Both changes fix the base point. Strict comparison for $t$ and
$-t$ implies that each takes $x(t)$ to $x(-t)$, since otherwise
each would give a strictly worse point at the other parameter.
Consequently $x(-t)=x(t)$, $p=0$, $y_j=-y_{n-j}$ and
$\epsilon_m=0$ for $n-m$ odd. Also $b$ is even in $t$ and
$b_j=(-1)^n b_{n-j}$. Pairing terms gives vanishing moments of
parity opposite to $n$. For $k=2$ we now have $g_0=g_1$,
so both vanish by \eqref{eq:reduced}. For $k\ge3$ the endpoints
remain slack by continuity. Thus the full cap holds and the
active indices are exactly those asserted.

Keeping even powers of the convergent series gives analytic
functions $X(s)$, $b(s)$ and $F(s)$ of $s=t^2$ for the tuple,
weights and cost. The series converge also for small negative $s$
by absolute convergence at $t=\sqrt{|s|}$. The node component
$y(s)$ of $X(s)$ remains strictly decreasing.

\subsection{Global optimality and the amplitude}

The branch gives feasible symmetric powers with cost $F(t^2)$.
For fixed $c\ne0$, if optimal decompositions outside its description
existed for arbitrarily large caps, apply Theorem~\ref{thm:alignment}
to a sequence of them. The resulting $y,\epsilon,p$ converge to
$x_*$ since $\alpha_n\to1$ forces $p\to0$. They must eventually
equal $X(t^2)$ by strict comparison, and \eqref{eq:regular} fixes
the weights. This contradiction gives global identification,
including $\alpha_n=1$ and
$|\lambda_j|/(A|c|)=|b_j|(1+t^2 y_j^2)^{d/2}$.

In fact each normalized minimum is independent of $c\ne0$ at
every $A\ge0$, even if we use \eqref{eq:gap} for arbitrary
$d\ge1$ and $k\ge0$. To pass from $c$ to $c'\ne0$, take
$r\in S^1$ with $c' r^d |c|=c |c'|$. Rotate each factor and
frame by $r$ and multiply every coefficient by $|c'|/|c|$.
This preserves the normalized target and product coordinates,
all coefficient inequalities and the power-sum condition. The
inverse change uses $r^{-1}$. It preserves the slopes and scaled
weights whenever they are defined, as well as the two phase
coordinates and the active set. Thus the threshold obtained at
$c=1$ works for every nonzero amplitude. This proves
Theorem~\ref{thm:branch}. \hfill$\square$

\section{The orbit and uniqueness for a fixed tensor}\label{sec:orbit}

We keep $2\le k<d$ and $c\ne0$. First we identify all
decompositions attaining the minimum under the cap. Then we
fix the resulting tensor and ask what happens if the bound on
its representations is relaxed.

\begin{theorem}[Orbit of the power sum]\label{thm:orbit}
For all sufficiently large $A$, uniformly for $c\ne0$, the
minimizing tensors form the $\mathcal T$-orbit of a symmetric
tensor. The stabilizer consists of the sign tuples of product one.
The orbit is homeomorphic to $(S^1)^{d-1}$, with $d$ symmetric
points. For each tensor in it, the feasible $k$-term decomposition
with unit factors is unique up to factor signs with the corresponding
coefficient changes and permutation of the terms.
\end{theorem}

\begin{proof}
Identify unit vectors with their complex coordinates. Use the
parameters $y,b$ from Theorem~\ref{thm:branch} at $s=t^2$. Take a
common frame $\zeta$ with $c\ii^n \zeta^d=|c|$, and set
\[
 P(x)=\frac{1+\ii x}{\sqrt{1+x^2}},\qquad
 r_j=A|c|b_j(1+t^2 y_j^2)^{d/2},\qquad
 Y_{\rm ref}=\sum_j r_j\big(\zeta P(t y_j)\big)^{\otimes d}.
\]
This is the symmetric optimizer given by the branch.
Write $R_q$ for the action of $q\in\mathcal T$. To see that
$R_q$ fixes the target, its coordinate against a product of
unit vectors is computed by rotating those vectors by $q_i^{-1}$.
In the multilinear form $\Real(c\prod_i z_i)$ these rotations
cancel. The action preserves the norm and feasibility.

For any minimizing decomposition, relabel and choose the frames
$u_i$ from Theorem~\ref{thm:branch}. Since $\alpha_n=1$ we have
$c\ii^n\prod_i u_i=|c|$. Hence $q_i=u_i/\zeta$ defines a member of
$\mathcal T$. The slopes and the definition of $b_j$ in
\eqref{eq:chart} give
\[
 v_{ij}=\varepsilon_{ij}q_i \zeta P(t y_j),\qquad
 \lambda_j\prod_i\varepsilon_{ij}=r_j,\qquad
 \varepsilon_{ij}=p_{ij}\sqrt{1+t^2 y_j^2}\in\{-1,1\},
\]
where $p_{ij}$ is the parallel coordinate in frame $u_i$.
This proves the orbit description at the level of decompositions.

\smallhead{Excluding extra stabilizers}
Product-one sign tuples fix every tensor. Having only these
stabilizers in $\mathcal T$ is an open condition. Indeed for
$w\in S^1$, $w\ne1$, some positive power satisfies $|w^m-1|\ge1/2$.
Otherwise $|w^m+1|>3/2$ for all $m$ and repeatedly doubling the
exponent would increase $|w^m-1|$ by a factor greater than $3/2$
at every step. If $R_q$ stabilizes a tensor and $q_i^2\ne1$, a
power of $q$ thus stabilizes it with $|q_i^2-1|\ge1/2$ for the
new tuple. For a convergent sequence of tensors with extra
stabilizers we can fix the slot on a subsequence and take a
convergent subsequence of the powered rotations by compactness.
The limit still gives an extra stabilizer by continuity.

As $A\to\infty$ with $c,\zeta$ fixed, the low layers of $Y_{\rm ref}$
in frame $\zeta$ tend to the target layers and the high layers to zero
by Section~\ref{sec:branch}. The limit is the nearest truncation
of \cite[Theorem~3.1]{approximation}. Rotation by $q\in\mathcal T$ carries
that truncation to the one in frames $q_i \zeta$, since it preserves
the phase. Uniqueness of the lines in the limit forces $q_i^2=1$
for every stabilizing rotation. Openness gives the same conclusion
for $Y_{\rm ref}$ at large caps. For amplitude $1$ take a fixed
reference frame $\zeta_0$. The general reference is obtained by the
common rotation $\zeta/\zeta_0$ and multiplication by $|c|$, by
Theorem~\ref{thm:branch}. Both commute with every slot rotation,
so the threshold works simultaneously for all $c\ne0$.

The squared-phase argument of Section~\ref{sec:pairclass} now
gives the torus and the $d$ symmetric points. If two rotations
give the same tensor, they differ by signs of product one.
These signs can be absorbed into the $\varepsilon_{ij}$ without
changing their product over $i$. This proves uniqueness for a fixed
tensor among the feasible decompositions.
\end{proof}

\begin{samepage}
\begin{theorem}[Removing the bound on representations]\label{thm:identify}
For all sufficiently large $A$, uniformly in $c\ne0$, fix any
minimizing tensor $Y$. Consider its real $k$-term decompositions
with unit factors, modulo permutations and compensated signs.
\begin{enumerate}
\item If $d\ge2k-1$, there is just one, with no bound imposed.
\item If $d\le2k-2$, let $\Lambda>A|c|$. There is a family of pairwise
inequivalent decompositions of $Y$ indexed by $|\tau|<\rho$
for some $\rho>0$. All weights are nonzero and have magnitude
less than $\Lambda$. At $\tau=0$ we have the feasible decomposition
and the factors and weights are continuous there. For every
$\tau\ne0$ in the interval some weight exceeds $A|c|$ in magnitude.
\end{enumerate}
\end{theorem}
\end{samepage}

We keep $Y$ fixed. The question of optimality at the larger bound $\Lambda$ is separate.

\subsection{Matching the factor lines when there are enough slots}\label{ssec:unique-lines}

Write $x_j=t y_j$ for the actual slopes in the proof of
Theorem~\ref{thm:orbit}. They are distinct by
Theorem~\ref{thm:branch}. The weights are nonzero by \eqref{eq:floor}. In every slot the factors lie on
distinct lines, since the line of $P(x)$ determines $x$.
We prove part~1 using just these properties.

As in Section~\ref{sec:pairunique}, let $v_{ij}$ be the original
factors and $v'_{ij}$ those of a competing decomposition. Assign
each competing term $j$ its own slot $f(j)$. Test against a product
with a perpendicular to $v'_{f(j),j}$ in each assigned slot. For
a fixed original term $a$, use $k-1$ further slots to kill the
other original terms, one per slot, by the same perpendicular
test. This is possible since $d\ge2k-1$. In any remaining slots
test along the factors of $a$.

All competing terms vanish. The original term $a$ must vanish too,
yet its pairing in each slot outside the image of $f$ is nonzero.
Thus some $v'_{f(j),j}$ matches the line of $v_{f(j),a}$. Since
each assigned factor can match at most one original label and
all $k$ labels are covered, the matches form a permutation.

To move the slot of $j$ from $i$ to $i'$, assign the other $k-1$
competing terms distinct slots avoiding both. This is possible
because $d-2\ge k-1$. The two permutations agree off $j$ and
hence also at $j$. We obtain a single permutation matching all
factor lines in every slot. Reorder and compensate signs. Isolating
each original term with $k-1$ perpendiculars as above now recovers
its coefficient. This proves part~1.

\subsection{Moving the slopes while preserving the moments}\label{ssec:prony}

For part~2, undo the fixed rotations $q_i \zeta$. In term $j$ the $d$ unit
factors together contribute a denominator $(1+x_j^2)^{d/2}$.
Define the moments for every integer $\ell\ge0$ by
\[
 m_\ell=\sum_j\beta_j x_j^\ell,\qquad
 \beta_j=\frac{r_j}{(1+x_j^2)^{d/2}}=A|c|b_j.
\]
For $0\le\ell\le d$ the entry with $\ell$ occurrences of $e_1$ is
$m_\ell$. We move the slopes and
weights while preserving every moment through degree $2k-2$,
including any above degree $d$. We interpolate on the old and
new lists together (Figure~\ref{fig:two-lists}).

Recall $D_j(x)=\prod_{h\ne j}(x_j-x_h)$. For new slopes
$\xi=(\xi_j)$ solve
\begin{equation}\label{eq:node-map}
 H_j(\xi)=\beta_j D_j(x)\prod_h(x_j-\xi_h)=\tau
 \qquad (0\le j<k).
\end{equation}
At $\xi=x$ this polynomial map vanishes and its derivative is
diagonal with entries $-\beta_j D_j(x)^2\ne0$. Local inversion
gives real analytic slopes $\xi(\tau)$ near zero with $\xi(0)=x$.
They remain distinct. For $\tau\ne0$ the two lists are disjoint
by \eqref{eq:node-map}. Put
\begin{equation}\label{eq:node-new}
 \beta'_j=
 \frac{\beta_j D_j(x)\prod_{h\ne j}(x_j-\xi_h)}
 {D_j(\xi)\prod_{h\ne j}(\xi_j-x_h)} .
\end{equation}
The denominator tends to $D_j(x)^2$, so $\beta'_j$ is continuous
at zero and equals $\beta_j$ there. Multiplying back the missing
factor gives
\[
 \beta'_j D_j(\xi)\prod_h(\xi_j-x_h)=-\tau.
\]

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[chart]
 \node[block,minimum width=59mm] (a) at (0,0)
   {old slopes $x_j$\\[2pt]$\tau/D_{x_j}=\beta_j$};
 \node[plate,minimum width=59mm] (b) at (7.45,0)
   {new slopes $\xi_j$\\[2pt]$\tau/D_{\xi_j}=-\beta'_j$};
 \node[minimum width=30mm] (t) at (3.725,-1.95)
   {$\displaystyle\sum_j\beta_j x_j^\ell-\sum_j\beta'_j\xi_j^\ell=0$};
 \draw[flowarrow] (a.south) -- ([xshift=6mm]t.north west);
 \draw[flowarrow] (b.south) -- ([xshift=-6mm]t.north east);
\end{tikzpicture}
\caption{Two lists, one interpolation. For $\tau\ne0$ let $D_a$
be the nodal derivative at $a$ on the combined list of $2k$ slopes.
The arrows collect the two contributions to $\tau$ times the
coefficient of degree $2k-1$ in the interpolant of $X^\ell$.
For $0\le\ell\le2k-2$ this coefficient vanishes.}
\label{fig:two-lists}
\end{figure}

Indeed, for $\tau\ne0$ the Lagrange basis polynomial at a node
$a$ of the combined list has leading coefficient $1/D_a$,
where $D_a$ is the product of its differences from all other
nodes. Interpolate $X^\ell$ for $0\le\ell\le2k-2$. Reading
the coefficient of $X^{2k-1}$ and multiplying by $\tau$ gives
\[
 0=\sum_a\frac{\tau a^\ell}{D_a}
   =\sum_j\beta_j x_j^\ell-\sum_j\beta'_j\xi_j^\ell .
\]
Since $d\le2k-2$, the new decomposition represents $Y$ after
restoring the rotations. Its unit factors are $q_i \zeta P(\xi_j)$
and its weights are $\beta'_j(1+\xi_j^2)^{d/2}$. Both tend to
their original values. Shrinking the interval keeps all weights
nonzero with magnitude less than $\Lambda$.

Any equivalence of two such decompositions would identify their
slope lists up to permutation, by the factor lines in just one
slot. The product in \eqref{eq:node-map} then gives the same
$\tau$. Thus the decompositions are pairwise inequivalent.
Theorem~\ref{thm:orbit} implies that only the central one obeys
the original cap, proving part~2. \hfill$\square$

\subsection{All local representations at a relaxed cap}

For example, take $k=3$ in Theorem~\ref{thm:identify} and fix the frames.
In order five $Y$ fixes $m_0,\ldots,m_5$. In order four $m_5$
can vary locally under any strict relaxation. For larger $k$ with
$k<d<2k-2$, several moments can move. We now describe \emph{every}
nearby representation, allowing the factors to vary independently across slots.

\begin{theorem}[Free moments]\label{thm:dimension}
Let $2\le k<d\le2k-2$. For all sufficiently large $A$, uniformly
in $c\ne0$, fix any minimizing tensor $Y$ and take its feasible
decomposition as in Theorem~\ref{thm:orbit}. In the fixed frames
$q_i \zeta$ the moments
\[
             (m_{d+1},\ldots,m_{2k-1})
\]
are local coordinates for the unrestricted real $k$-term
representations of $Y$ at this decomposition. The slopes and
affine weights depend real analytically on these $2k-d-1$
parameters. Distinct nearby parameter values give inequivalent
decompositions. Every $\Lambda>A|c|$ allows a whole neighborhood,
while the original bound allows just the central point.
\end{theorem}
\begin{proof}
Choose the representative with factors $q_i \zeta P(x_j)$ as in
Section~\ref{ssec:prony}. Undo the rotations $q_i \zeta$.
The tensor in these frames is symmetric.
In each slot the factor lines are pairwise distinct and each
weight is nonzero. These properties persist for nearby
representations. For a chosen term and slots $i,i'$, kill the
other $k-1$ terms by perpendicular contractions outside this
pair, possible since $d-2\ge k-1$. Contract any remaining slots
outside the pair along the chosen factors. What remains is a
nonzero multiple of the outer product of the two chosen factors.
Symmetry under the swap forces their lines to coincide.
This holds for every pair. All factors still have positive first
coordinate, so the factors of each term coincide.

Thus we can use the affine coordinates $(\beta,x)$ from
Section~\ref{ssec:prony}, even though our initial search allowed
arbitrary products. They are recovered continuously from the
unit factors and weights by taking the slope in the first slot
and dividing the weight by $(1+x_j^2)^{d/2}$. Consider the full
moment map
\[
 (\beta,x)\longmapsto(m_0,\ldots,m_{2k-1}),\qquad
 m_\ell=\sum_j\beta_j x_j^\ell .
\]
A vector $(\dot\beta,\dot x)$ in its differential kernel satisfies
\[
 \sum_j\big(\dot\beta_j p(x_j)+\beta_j\dot x_j p'(x_j)\big)=0
 \quad\text{for every }p\text{ of degree at most }2k-1.
\]
For $B_i(X)=\prod_{j\ne i}(X-x_j)$ take $p=(X-x_i)B_i^2$.
Only $\beta_i\dot x_i B_i(x_i)^2$ remains, forcing $\dot x_i=0$.
Then $p=B_i^2$ gives $\dot\beta_i=0$. The differential is invertible.

Apply the analytic inverse function theorem and fix the first
$d+1$ moments, precisely the entries of the rotated tensor.
The remaining moments vary freely. Restoring unit factors and
rotations gives all nearby representations of $Y$. Factor lines
determine slopes. Restoring positive orientations with compensating
coefficient signs leaves the affine weights unchanged. Thus
equivalent representations have identical moments also above
degree $d$. Continuity keeps the weights nonzero and strictly
below any relaxed bound in magnitude near the given point.
Theorem~\ref{thm:orbit} excludes all other points under the
original bound.
\end{proof}

\section{The fourth-order coefficient}\label{sec:quartic}

We finish Theorem~\ref{thm:cap} by computing the second coefficient
of $F(s)$ without differentiating the optimal nodes. In addition
to $M=\binom d{n+2}$ and $V=V_k$, put
\[
 N=\binom dn,\quad P=\binom d{n+4},\quad
 h=\frac V2,\quad R_4=\sum_j(y_j^*)^4,\quad
 E=\frac{V^2}8-\frac{R_4}4,\quad U=\frac{2MV}n,
\]
where a binomial coefficient above degree $d$ vanishes. Then
\begin{equation}\label{eq:quartic}
 \begin{aligned}
 S&=\begin{cases}0& k=3,\\
 (2M R_4-UV)/(k-3)& k\ne3,\end{cases}\\
 B&=M(h^2+2E)-2P(h^2-E)+Uh+
       \left(\frac d2-1\right)S-\frac{(MV+U)^2}{4N}.
 \end{aligned}
\end{equation}
The first two terms come from the high layers at fixed parameters.
The next two measure the change of the active bounds, and the
last is the improvement from adjusting the low layers.

\subsection{Two sums of multipliers}

Let $\eta_i$ be the fixed multipliers of \eqref{eq:mult}, including
both entries $M/2$ for $k=2$. Testing that identity on
$u_i=y_i^*$ and on $u_i=(y_i^*)^3$ gives
\[
 \sum_i\eta_i=U,\qquad \sum_i\eta_i(y_i^*)^2=S .
\]
For the first variation $A_i u=n$. For the second, summing the
differences of cubes divided by the differences of nodes yields
$n(y_i^*)^2-(y_i^*)^2+V-(y_i^*)^2=(k-3)(y_i^*)^2+V$ by centering.
When $k=3$ the only active node is zero.

\subsection{Expansion at the fixed tuple}

In this subsection write $y=y^*$ and $D_j=D_j(y)$. The divided
differences of Section~\ref{sec:nodes} give
\[
 p_{n+4}(y)=\sum_j y_j^{n+4}/D_j=h^2-E .
\]
For detail, write $R_a(I)=\sum_{i\in I}y_i^a$, suppressing $I$
on the right, and let $r=|I|$. The next two identities after
\eqref{eq:moments} are
\[
 \begin{aligned}
 6p_{r+2}(I)&=R_1^3+3R_1R_2+2R_3,\\
 24p_{r+3}(I)&=R_1^4+6R_1^2R_2+3R_2^2+8R_1R_3+6R_4 .
 \end{aligned}
\]
Both start at zero on the empty set. On adjoining $j$, substitute
$R_a+y_j^a$ for $R_a$. The increments after division by $6$ and
$24$ are $y_j p_{r+2}(I\cup\{j\})$ and
$y_j p_{r+3}(I\cup\{j\})$, respectively, exactly as in the
recurrence of Section~\ref{sec:nodes}. Setting $R_1=0$ on the
full set proves the formula. Also $E$ is the fourth elementary
symmetric sum, zero when $k<4$. Indeed the same substitutions
in the formulas
\[
 \begin{aligned}
 e_1&=R_1,\qquad 2e_2=R_1^2-R_2,\qquad
 6e_3=R_1^3-3R_1R_2+2R_3,\\
 24e_4&=R_1^4-6R_1^2 R_2+3R_2^2+8R_1R_3-6R_4
 \end{aligned}
\]
give the increments $y_j e_{a-1}(I)$ of $e_a$, starting with
$e_0=1$ and all positive degrees zero on the empty set.

For the next computations let $[t^2]f$ denote the limit of
$(f(t)-f(0))/t^2$ when it exists. At $x=x_*$ and $n\ge2$,
\[
 \ell_{j,n-2}=\frac{y_j^2-h}{D_j},\qquad
 [t^2]b_j=\frac{h-y_j^2}{D_j}.
\]
Indeed the first vector on the right has moments
$p_{m+2}-h p_m=\ind_{m=n-2}$ for $0\le m\le n$ by
\eqref{eq:moments}. The second equality follows from
\eqref{eq:regular} with $f_{n-1}=0$ and $f_{n-2}=-1$.
For $n=1$, $b_j$ is constant here and $y_j^2=h$, so the
second equality still holds. At every active index $D_j^2=1$,
whence
\[
 [t^2]g_j=-h-(d/2-1)y_j^2 .
\]
We have $H_{n+2}(0,x_*)=h$ and
$[t^2]H_{n+2}=h p_{n+2}-p_{n+4}=E$. In degree $n+4$,
if present, $[t^2]H_{n+4}=h^2-E$. The opposite parity layers
vanish by reflection at the fixed tuple. The two step changes in
Section~\ref{sec:branch} give the same weights there up to signed
reversal. Higher degrees have too many powers of $t$ to contribute.
Using $\alpha_{n+2}=-1$ and $\alpha_{n+4}=1$ gives
\[
 [t^2]L(t,x_*)=M(h^2+2E)-2P(h^2-E)=:B_0 .
\]

\subsection{Motion of the minimizer}

Write $D=X'(0)$ and extend $Q$ to ignore the node coordinates.
Use $\mathcal L_*(t,x)=L(t,x)-\sum_i\eta_i g_i(t,x)$ with the
fixed limiting multipliers. The subtracted sum vanishes along
the branch. Divide stationarity of $J$ by $t^2$ and let $t\to0$.
Since $DQ$ is linear, $DQ(x_*)=0$ and $\mu(t)\to\mu_*$, we get
\[
 D_x\mathcal L_*(0,x_*)[u]=-DQ(D)[u].
\]
At zero step, with nodes fixed and $p=0$, $L=MV(1+\epsilon_n)$
and each active $g_j=(1-(1+\epsilon_n)^2)/2$. Hence on variations
$u=(0,\Delta\epsilon,0)$ we have
$D_x\mathcal L_*(0,x_*)[u]=(MV+U)\Delta\epsilon_n$.
Since the phase is identically zero on the branch,
\[
 D_p=0,\qquad D_{\epsilon_n}=-\frac{MV+U}{2N},\qquad
 D_{\epsilon_m}=0\quad(m<n),\qquad Q(D)=\frac{(MV+U)^2}{4N}.
\]

Both $(t,X(t^2))$ and $(t,x_*)$ tend to $(0,x_*)$, with
difference divided by $t^2$ tending to $(0,D)$. Continuous
differentiability, applied along the segment joining the arguments,
gives
\[
 \lim_{t\to0}\frac{\mathcal L_*(t,X(t^2))-\mathcal L_*(t,x_*)}{t^2}
 =D_x\mathcal L_*(0,x_*)[D]=-2Q(D).
\]
Meanwhile $Q(X(t^2))/t^4\to Q(D)$ by homogeneity in the error
and phase variables. Thus in
$F(t^2)=Q(X(t^2))+t^2\mathcal L_*(t,X(t^2))$ the first coefficient
is $MV$, and the next is
$B_0+Uh+(d/2-1)S-Q(D)$, proving \eqref{eq:quartic}.
Analyticity gives $F(s)=MV s+B s^2+s^3 R(s)$ with $R$ analytic
near zero. Bounding $R$ there gives the uniform sixth-order estimate.
Together with Theorems~\ref{thm:branch}, \ref{thm:orbit},
\ref{thm:identify} and~\ref{thm:dimension}, this proves Theorem~\ref{thm:cap}.

\begin{table}[htbp]
\centering
\caption{Coefficients of $G(A)=MV t^2+B t^4+O_{d,k}(t^6)$.
Here $MV=C$. The fourth-order correction can have either sign.}
\label{tbl:quartic}
\begin{tabular}{@{}ccccrr@{}}
\toprule
$(d,k)$ & $t$ & $V$ & $R_4$ & $MV$ & $B$\\
\midrule
$(3,2)$ & $A^{-1}$ & $1/2$ & $1/8$ & $1/2$ & $1/4$\\
$(4,3)$ & $A^{-1/2}$ & $2$ & $2$ & $2$ & $7/3$\\
$(5,4)$ & $A^{-1/3}$ & $3$ & $13/4$ & $3$ & $6$\\
$(8,5)$ & $A^{-1/4}$ & $3\sqrt2$ & $5$ & $84\sqrt2$ & $1148/5$\\
$(8,2)$ & $A^{-1}$ & $1/2$ & $1/8$ & $28$ & $-168$\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tbl:quartic} uses \cite[Proposition~2.2]{nodes} and,
for $k=5$, \cite[Theorem~3.2]{nodes}. The unscaled squared nodes in
that case are $1,1/2,0,1/2,1$, and the fourth power of the scale
is $2$. These give $V=3\sqrt2$ and $R_4=5$.

\section{The least coefficient cap for a given accuracy}\label{sec:budget}

Phan, Tichavsk\'y and Cichocki \cite[(3), (4) and (36)]{phan} study
two problems with unit factors. One minimizes the sum of squared
coefficients under an error bound. The other minimizes the error
under a bound on that sum. Here we bound each coefficient separately. We now prescribe the allowed excess
$\varepsilon$ in \eqref{eq:gap}, normalized by $|c|^2$.
The term count in \cite[Section~4]{approximation} uses a tolerance on the full relative error.

\begin{corollary}\label{cor:budget}
Fix $c\ne0$ and $2\le k<d$. Take $H=G$ or $H=G^{\rm sym}$, $C=\binom d{k+1}V_k$ and $p=(k-1)/2$.
For every $\varepsilon>0$ the least feasible cap
$A_\varepsilon=\min\{A\ge0:H(A)\le\varepsilon\}$ exists.
For $\varepsilon\le H(0)$ we have $H(A_\varepsilon)=\varepsilon$.
As $\varepsilon\downarrow0$,
\[
 \varepsilon^p A_\varepsilon\longrightarrow C^p,\qquad
 \frac{A_{\varepsilon/2}}{A_\varepsilon}\longrightarrow 2^p .
\]
\end{corollary}
\begin{proof}
Write every coefficient as $A$ times a number in $[-|c|,|c|]$.
This gives a fixed compact parameter space for either minimum.
Minimizing the jointly continuous objective over this compact space
gives a continuous function of $A$.
The feasible sets are nested, making $H$ nonincreasing.
Also $H$ is positive and tends to zero by \cite[Corollary~3.2]{approximation}
and Theorem~\ref{thm:coefficients}. Thus the feasible caps form a
nonempty closed subset of $[0,\infty)$ and have a least element.
For $\varepsilon\le H(0)$, the intermediate value theorem and
minimality give equality there. Positivity and monotonicity force
$A_\varepsilon\to\infty$. Substitute the least cap into
$A^{1/p}H(A)\to C$ and raise to the power $p$. Taking the ratio at
$\varepsilon/2$ and $\varepsilon$ proves the last limit.
\end{proof}

For $d=3$, $k=2$, Theorem~\ref{thm:coefficients} and
\cite[Proposition~2.2]{nodes} give $A^2G(A)\to1/2$. Table~\ref{tbl:halving} shows how the
cost of halving the excess changes with the number of terms.

\begin{table}[!ht]
\centering
\caption{Limiting multiplier of the least coefficient cap when the
allowed excess $\delta(Y)$ in~\eqref{eq:gap} is halved, for fixed $d>k$ and $c\ne0$. Both choices
of $H$ give the same multiplier.}
\label{tbl:halving}
\smallskip
\begin{tabular*}{.93\linewidth}{@{\extracolsep{\fill}}lrrrrrr@{}}
\toprule
Real products $k$ & 2 & 3 & 4 & 5 & 11 & 21\\
\midrule
Limit of $A_{\varepsilon/2}/A_\varepsilon$ &
$\sqrt2$ & $2$ & $2^{3/2}$ & $4$ & $32$ & $1\,024$\\
\bottomrule
\end{tabular*}
\end{table}

\section*{Conclusion}

Two terms admit a symmetric optimum at every cap. For $3\le k<d$, saturation at small caps and exact alignment
at sufficiently large caps have different causes. The spare
slot argument gives saturation without imposing any relation
between slots. Alignment follows from a strict decrease in
error unless the slot slopes agree after rotating the frames.

For three terms a symmetric optimum is impossible throughout
a nonempty interval of small positive caps in high orders
\cite{breaking}. The large-cap argument here supplies no
effective starting cap for the full classification when
$k\ge3$. The range of caps allowing symmetric solutions for
$4\le k<d$ remains open.

\smallhead{Formalization and assistance}
The distribution at
\href{https://github.com/ixixi/flattening-border-rank/tree/v1.2.1}{%
\texttt{ixixi/flattening-border-rank}, tag \texttt{v1.2.1}},
contains this paper, the matching statement index
\texttt{FORMALIZATION.md} and checks in \texttt{checks/Verify.lean}.
The \href{https://github.com/ixixi/flattening-border-rank/tree/827d6e6cb16712d6fda4d5f9957e68de27e23f2f/FlatteningBorderRank}{%
Lean source at commit \texttt{827d6e6cb167}} uses the conventions of \cite{sim}.

AI systems contributed to proofs, literature searches, formalization,
writing, diagrams and typesetting. Supplied AI-generated notes suggested
the coefficient asymptotics, the interpolation grids, the
large-cap classification and the fourth-order formula.
AI feedback prompted the questions on small caps, equality in the
two-term comparison and uniqueness without the bound. A further
AI-generated note proposed counting the free moments.

\end{document}